\documentclass[11pt]{amsart}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.1in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremAp}{Theorem A$'$}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}
\newtheorem*{example*}{Example}

\newcommand{\C}{\mathcal C}
\newcommand{\D}{\mathcal D}
\newcommand{\Zc}{\mathcal Z}
\renewcommand{\Vec}{\mathrm{Vec}}
\newcommand{\Rep}{\mathrm{Rep}}
\newcommand{\FP}{\mathrm{FP}}
\newcommand{\FPdim}{\operatorname{FPdim}}
\newcommand{\Gr}{\mathrm{Gr}}
\newcommand{\End}{\mathrm{End}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\Irr}{\mathrm{Irr}}
\newcommand{\Hig}{\mathrm{Hig}}
\newcommand{\Jac}{\mathrm{Jac}}
\newcommand{\Ext}{\mathrm{Ext}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\Ind}{\mathrm{Ind}}
\newcommand{\Res}{\mathrm{Res}}
\newcommand{\one}{\mathbf 1}
\newcommand{\Nm}{\operatorname{Nm}}
\newcommand{\OO}{\mathcal O}
\newcommand{\Pp}{\mathfrak P}
\newcommand{\tC}{\widetilde{\C}}
\newcommand{\Ec}{\mathcal E}
\newcommand{\Kk}{\mathbb K}
\newcommand{\Sop}{\mathsf S}
\newcommand{\sgn}{\one_-}

\begin{document}

\title[Tensor categories of prime Frobenius--Perron dimension]{Tensor categories of prime Frobenius--Perron dimension}

\thanks{\emph{Provenance.} The argument was found by Claude in the pivotal case, and then rewritten and extended to the general case by Claude. The reduction to integral categories in Section~\ref{sec:integral} was suggested by P.~Etingof. See the section ``Provenance'' at the end of the paper.}


\begin{abstract}
Etingof, Gelaki, Nikshych and Ostrik conjectured that every finite tensor category $\C$ over $\mathbb C$ of prime Frobenius--Perron dimension $p$ is equivalent to $\Vec^\omega_{\mathbb Z/p}$ for some $\omega\in H^3(\mathbb Z/p,\mathbb C^\times)$ (Conjecture~9.14.8 of their book); for integral $\C$ this says that every quasi-Hopf algebra of dimension $p$ over $\mathbb C$ is twist equivalent to the group algebra $\mathbb C[\mathbb Z/p]$ with the associator given by a $3$-cocycle. We prove this conjecture in full, over any algebraically closed field of characteristic zero. We first show that a finite tensor category whose Frobenius--Perron dimension is an odd integer, or equals $2$, is integral, extending a result of Etingof--Nikshych--Ostrik and Gelaki--Nikshych from fusion categories; this reduces the conjecture to representation categories of quasi-Hopf algebras, which we then prove to be semisimple. The proof of semisimplicity uses the theory of projective objects in factorisable categories of Gainutdinov and Runkel, Shimizu's classification of ribbon structures on Drinfeld centres, and the identity $S(t)=t$ for a two-sided integral $t$ of a unimodular quasi-Hopf algebra, which we deduce from a Frobenius system of Bulacu and Caenepeel.
\end{abstract}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}

\subsection{Tensor categories of prime Frobenius--Perron dimension}

In this paper we prove in full the conjecture of Etingof, Gelaki, Nikshych and Ostrik \cite[Conjecture~9.14.8]{EGNO} that every finite tensor category of prime Frobenius--Perron dimension $p$ over an algebraically closed field of characteristic zero is equivalent to $\Vec^\omega_{\mathbb Z/p}$. In particular, every quasi-Hopf algebra of dimension $p$ is twist equivalent to $\mathbb C[\mathbb Z/p]$ with associator given by a $3$-cocycle; this is the case of the conjecture in which the category is integral.

A finite-dimensional Hopf algebra of prime dimension $p$ over $\mathbb C$ is isomorphic to the group algebra $\mathbb C[\mathbb Z/p]$, by a theorem of Zhu \cite{Zhu}. Quasi-Hopf algebras, introduced by Drinfeld, are the algebraic counterpart of finite tensor categories with integer Frobenius--Perron dimensions: such a category is equivalent to $\Rep H$ for a finite-dimensional quasi-Hopf algebra $H$, and the Frobenius--Perron dimension of $\Rep H$ equals $\dim H$ \cite[Prop.~2.6]{EO}. The group algebra $\mathbb C[\mathbb Z/p]$, with its trivial coproduct and with associator given by a $3$-cocycle $\omega$ on $\mathbb Z/p$, is a quasi-Hopf algebra of dimension $p$, and its representation category is the pointed fusion category $\Vec^\omega_{\mathbb Z/p}$. In the semisimple case there are no others: a fusion category of prime Frobenius--Perron dimension $p$ is equivalent to $\Vec^\omega_{\mathbb Z/p}$ \cite[Cor.~8.30]{ENO05}, \cite[Cor.~9.14.5]{EGNO}, and consequently a semisimple quasi-Hopf algebra of prime dimension is twist equivalent to $\mathbb C[\mathbb Z/p]$ with associator given by a $3$-cocycle \cite[Cor.~8.31]{ENO05}, \cite[Cor.~9.14.6]{EGNO}. Etingof, Gelaki, Nikshych and Ostrik conjectured that the classification of fusion categories of prime Frobenius--Perron dimension holds for every finite tensor category of prime Frobenius--Perron dimension \cite[Conjecture~9.14.8]{EGNO}; for integral categories this says that the semisimplicity assumption in the classification of quasi-Hopf algebras of prime dimension can be dropped. The main results of this paper, Theorems~A and~A$'$ below, prove this conjecture in full.

\begin{theoremA}\label{thm:A}
Let $H$ be a finite-dimensional quasi-Hopf algebra over $\mathbb C$ of prime dimension $p$. Then $H$ is semisimple, $\Rep H\simeq\Vec^\omega_{\mathbb Z/p}$ for some $3$-cocycle $\omega$, and $H$ is twist equivalent to $\mathbb C[\mathbb Z/p]$ with the associator defined by $\omega$.
\end{theoremA}

In categorical language, and without an integrality assumption, the result reads as follows.

\begin{theoremAp}
Let $\C$ be a finite tensor category over $\mathbb C$, and suppose that $\FPdim\C=p$ is prime. Then $\C$ is integral and semisimple, and hence $\C\simeq\Vec^\omega_{\mathbb Z/p}$.
\end{theoremAp}

Theorem~A$'$ is Conjecture~9.14.8 of \cite{EGNO}. Its last assertion follows from semisimplicity by \cite[Cor.~8.30]{ENO05}, and Theorem~A follows from Theorem~A$'$ applied to $\C=\Rep H$: a fibre functor on $\Vec^\omega_{\mathbb Z/p}$ identifies $H$, up to twist, with $\mathbb C[\mathbb Z/p]$ with associator $\omega$. Both theorems hold over any algebraically closed field of characteristic zero (Corollary~\ref{cor:anyfield}), which is the setting of \cite[Chapter~9]{EGNO}. The content of the paper is the integrality of $\C$ (Theorem~D below) and, for integral $\C$, its semisimplicity.

\subsection{Previous results}

For fusion categories, that is, in the semisimple case, the classification of categories of prime Frobenius--Perron dimension is due to Etingof, Nikshych and Ostrik \cite[Cor.~8.30]{ENO05}. For Hopf algebras over $\mathbb C$ the statement of Theorem~A is the Kac--Zhu theorem: Kac proved it for semisimple Hopf algebras and Zhu in general \cite{Zhu}; see \cite[Cor.~9.14.7]{EGNO} for a proof based on Radford's $S^4$ formula, which, as noted there, does not extend directly to quasi-Hopf algebras. In the quasi-Hopf setting, Etingof introduced the Frobenius--Perron dimension of an integral $\mathbb Z_+$-ring and showed that a non-semisimple integral finite tensor category of prime Frobenius--Perron dimension has at least four simple objects \cite[Prop.~7.1(i)]{E18}; consequently a quasi-Hopf algebra of prime dimension at most $31$ is commutative and cocommutative \cite[\S1]{E18}. The same paper records that the conjecture was open even in characteristic zero, and improves known bounds for Hopf algebras of prime dimension in positive characteristic \cite[\S8]{E18}.

For the reduction to integral categories we follow results on weakly integral fusion categories, that is, fusion categories whose Frobenius--Perron dimension is an integer. Etingof, Nikshych and Ostrik showed that the Frobenius--Perron dimensions of simple objects of such a category are square roots of integers \cite[Prop.~8.27]{ENO05}. Gelaki and Nikshych deduced that a weakly integral fusion ring has a faithful grading by an elementary abelian $2$-group whose trivial component is integral, and hence that a fusion category of odd Frobenius--Perron dimension is integral \cite[Thm.~3.10, Cor.~3.11]{GN}; see also \cite[Prop.~3.5.7, Cor.~3.5.8]{EGNO}.

Our proof uses three bodies of work in an essential way. Gainutdinov and Runkel \cite{GR} developed the theory of projective objects, the open Hopf link and the modified trace in factorisable finite tensor categories; in particular they showed that a non-semisimple factorisable pivotal finite tensor category in characteristic zero contains a simple projective object \cite[Thm.~3.4]{GR}, and that the Higman ideal is stable under the $S$-transformation \cite[Thm.~8.4]{GR}. Farsad, Gainutdinov and Runkel \cite{FGR} computed the square of the $S$-transformation on internal characters of a factorisable ribbon category. Shimizu \cite{Sh2} classified the ribbon structures on the Drinfeld centre of a finite tensor category; in particular the Drinfeld centre of a category that is spherical in the sense of Douglas, Schommer-Pries and Snyder \cite{DSS} is ribbon. Finally, we use the integral theory of quasi-Hopf algebras of Hausser and Nill in the form given by Bulacu and Caenepeel \cite{BC}.

\subsection{The main technical results}

The first technical result removes the integrality hypothesis. For a finite tensor category $\C$ with simple objects $L_i$ and projective covers $P_i$, write $d_i=\FPdim L_i$; then $\FPdim\C=\sum_{i,j}[P_i:L_j]\,d_id_j$ \cite[Def.~6.1.7]{EGNO}.

\begin{theoremD}
Let $\C$ be a finite tensor category over an algebraically closed field, and suppose that $\FPdim\C$ is an integer. Then $d_i^2\in\mathbb Z$ for every $i$, and $d_id_j\in\mathbb Z$ whenever $[P_i:L_j]\neq0$. The category $\C$ has a faithful grading $\C=\bigoplus_{x\in \mathsf E}\C_x$ by an elementary abelian $2$-group $\mathsf E$, compatible with its decomposition into blocks, whose trivial component is integral, and $\FPdim\C=|\mathsf E|\,\FPdim\C_1$ with $\FPdim\C_1\in\mathbb Z$. In particular, if $\FPdim\C$ is odd or equal to $2$, then $\C$ is integral.
\end{theoremD}

This is Proposition~\ref{prop:grading} and Theorem~\ref{thm:integral}. For fusion categories it is the result of Etingof--Nikshych--Ostrik and Gelaki--Nikshych recalled above. In the non-semisimple case the identity $\FPdim(\sum_iL_i\otimes L_i^*)=\FPdim\C$, on which the fusion argument rests, is not available. It is replaced by a comparison of $\FPdim\C=\sum[P_i:L_j]d_id_j$ with its Galois conjugates, which also shows that the grading respects the blocks.

Let $\D$ be a factorisable pivotal finite tensor category over $\mathbb C$ with integer Frobenius--Perron dimensions, of Frobenius--Perron dimension $N$. Gainutdinov and Runkel attach to each object $M$ of $\D$ the open Hopf link $\sigma([M])$, a natural endomorphism of the identity functor; on a simple projective object $V$ it acts by a scalar $\omega_V([M])$, and $\omega_V$ is a character of the Grothendieck ring $\Gr(\D)$. For a character $\chi$ of $\Gr(\D)$ we form the number
\[
f_\chi=\sum_{U,W}\chi(U^*)\,C_{UW}\,\chi(W),
\]
where $U,W$ run over the simple objects and $(C_{UW})$ is the Cartan matrix; in the semisimple case $f_\chi$ is the formal codegree of $\chi$. We show (Proposition~\ref{prop:chars}) that the characters $\chi$ with $f_\chi\neq0$ are the central characters $\omega_V$ of the simple projective objects $V$, and that $V\mapsto\omega_V$ is a bijection onto them. The character $\FPdim$ is one of them; let $Q_0$ be the corresponding simple projective object and put $f_V=f_{\omega_V}$.

\begin{theoremB}
Assume in addition that the pivotal structure of $\D$ comes from a ribbon structure. Then for every simple projective object $V$ of $\D$,
\[
N\,\omega_V(Q_0^*)^2=f_V\,(\FPdim V)^2 .
\]
\end{theoremB}

This is Theorem~\ref{thm:identity}; it is the non-semisimple analogue of the identity $\dim\C=f_V\dim(V)^2$ in a modular fusion category. The ribbon hypothesis cannot be weakened to pivotality: Remark~\ref{rem:counterex} gives a factorisable pivotal category, the Drinfeld centre of $\Vec_{\mathbb Z/3}$ with a non-spherical pivotal structure, in which the identity fails.

The third technical result concerns integrals of quasi-Hopf algebras. Recall that a finite-dimensional quasi-Hopf algebra is unimodular if it has a nonzero two-sided integral.

\begin{theoremC}
Let $H$ be a finite-dimensional unimodular quasi-Hopf algebra over $\mathbb C$ with antipode $S$, and let $t$ be a two-sided integral of $H$. Then $S(t)=t$.
\end{theoremC}

This is the first part of Theorem~\ref{thm:U}. For Hopf algebras it is the classical identity $S(\Lambda)=\Lambda$ for a two-sided integral $\Lambda$ of a unimodular Hopf algebra.

\subsection{Outline of the proof}

Let $\C$ be as in Theorem~A$'$. By Theorem~D, $\C$ is integral (Section~\ref{sec:integral}). Suppose that $\C$ is not semisimple. The proof derives a contradiction in five steps.

\emph{Step 1.} For a factorisable pivotal integral finite tensor category $\D$ we establish the correspondence between characters with $f_\chi\neq0$ and simple projective objects described above (Section~\ref{sec:chars}). Its proof uses the stability of the Higman ideal under the $S$-transformation \cite[Thm.~8.4]{GR}. The object $Q_0$ plays the role that the unit object plays in the semisimple case.

\emph{Step 2.} If the pivotal structure comes from a ribbon structure, Theorem~B holds (Section~\ref{sec:identity}). The proof uses the formula $S^2(\varphi_M)=\varphi_{M^*}$ of Farsad, Gainutdinov and Runkel, which requires the ribbon hypothesis.

\emph{Step 3.} A norm argument turns Theorem~B into $f_V=N$ and $\omega_V=\xi_V\cdot\FPdim$, with $\xi_V$ a ``phase function'', whenever $\FPdim V$ is prime to $N$, or to $N/c$ for a divisor $c$ of $N$ with $c\mid f_V$. The phase functions form a group $\Xi$, and a multiplicity count in $Q_0\otimes Q_0^*$ then shows that the unit object is projective (Section~\ref{sec:count}).

\emph{Step 4.} If $\C$ is pivotal, the triviality of the group of tensor automorphisms of the identity functor (Lemma~\ref{lem:prelim}) shows that $\C$ is spherical in the sense of Douglas, Schommer-Pries and Snyder. By Shimizu's theorem $Z(\C)$ is ribbon, and Steps 1--3 apply to $\D=Z(\C)$, with $N=p^2$ (Section~\ref{sec:pivotal}).

\emph{Step 5.} In general, Radford's formula provides an action of $\mathbb Z/2$ on $\C$ by the double dual functor. Its equivariantisation $\tC$ is pivotal of Frobenius--Perron dimension $2p$. Theorem~C shows that $\tC$ is unimodular, so that $Z(\tC)$ is ribbon by Shimizu's theorem. A refined version of Steps 1--3, using the invertible object of $Z(\tC)$ that comes from the sign representation of $\mathbb Z/2$, applies to $Z(\tC)$, with $N=4p^2$ (Sections~\ref{sec:cover}--\ref{sec:nonpivotal}).

Primality of $p$ enters through the norm arguments (via $p\nmid\FPdim V$) and through the final count. That $p$ is odd enters in the $2$-adic step of Section~\ref{sec:nonpivotal}; the case $p=2$ is elementary. Characteristic zero enters through the injectivity of $\sigma$, complex absolute values, the vanishing of $\Ext^1(\one,\one)$, and the semisimplicity of automorphisms of finite order; the reduction to integral categories works over any algebraically closed field.

\subsection{Conventions}

All categories and algebras are over $\mathbb C$, except in Section~\ref{sec:integral}, which works over an arbitrary algebraically closed field. Tensor categories and tensor functors are as in \cite{EGNO}. A finite tensor category is \emph{integral} if all its objects have integer Frobenius--Perron dimensions. For an object $X$ of a rigid category, $X^*$ is its left dual and $X^{**}$ its double dual; in a pivotal category we identify left and right duals by the pivotal structure. We write $T=(-)^{**}$ for the double dual functor. For a finite tensor category, $D$ denotes its distinguished invertible object \cite{ENO04}, and the category is unimodular if $D\cong\one$. For a quasi-Hopf algebra we use the conventions of \cite{BC}: $\Phi=X^1\otimes X^2\otimes X^3$ is the associator with inverse $\Phi^{-1}=x^1\otimes x^2\otimes x^3$, $S$ is the antipode, $\alpha,\beta$ are the distinguished elements, and Sweedler notation $\Delta(h)=h_1\otimes h_2$ is used.

\section{Factorisable categories and the results used}\label{sec:inputs}

This section fixes notation for finite tensor categories and restates, in that notation, the published results on which the proof rests.

\subsection{Notation}

Let $\D$ be a finite tensor category. We write $\Irr(\D)$ for the set of isomorphism classes of simple objects. For $U\in\Irr(\D)$, $P_U$ denotes its projective cover, and we put $d_U=\FPdim U$, $p_U=\FPdim P_U$ and $C_{UW}=[P_U:W]$, the Cartan matrix. Then $[P_U]=\sum_WC_{UW}[W]$ in the Grothendieck ring $\Gr(\D)$, and $\FPdim\D=\sum_Ud_Up_U$. The blocks of $\D$ are the classes of the equivalence relation on $\Irr(\D)$ generated by $C_{UW}\neq0$; all composition factors of an indecomposable object lie in one block.

We write $\Pi=\Pi(\D)$ for the set of simple projective objects. For $V\in\Pi$ the block of $V$ is $\{V\}$. Indeed, a simple projective object is injective, so it is a direct summand of any indecomposable projective object in which it occurs as a composition factor. Hence $C_{UV}=C_{VU}=\delta_{UV}$ for $V\in\Pi$.

A \emph{character} of $\Gr(\D)$ is a ring homomorphism $\chi\colon\Gr(\D)\to\mathbb C$. For $x\in\Gr(\D)$ we write $\chi(x)$, and for an object $M$ we write $\chi(M)=\chi([M])$. We denote by $\FP$ the character $\FPdim$.

\subsection{Factorisable pivotal categories}

In Sections~\ref{sec:chars}--\ref{sec:count}, $\D$ is a factorisable pivotal finite tensor category. Then $\D$ is unimodular \cite[Prop.~4.5]{ENO04}, $P_U^*\cong P_{U^*}$, the ring $\Gr(\D)$ is commutative, and the Cartan matrix is symmetric \cite[Cor.~5.9, Prop.~5.10]{GR}.

Fix a projective generator $G$ of $\D$, and let $\Ec=\End(G)$. Then $\End(\Id_\D)\cong Z(\Ec)=\bigoplus_BZ(\Ec_B)$, where $B$ runs over the blocks. Each $Z(\Ec_B)$ is a local algebra, and its residue map is $\alpha\mapsto\langle\alpha_U\rangle$ for any $U\in B$, where $\alpha_U=\langle\alpha_U\rangle\,\mathrm{id}_U$ \cite[Prop.~7.2]{GR}. For $V\in\Pi$ we have $Z(\Ec_V)=\mathbb C$; let $e_V\in\End(\Id_\D)$ be the corresponding block idempotent, which is the identity on the block of $V$ and zero on all other blocks.

The following results are due to Gainutdinov and Runkel. We use the numbering of the arXiv version \cite{GR}. The results are stated in \cite{GR} under their Condition P, which holds in characteristic zero \cite[Lemma~3.2]{GR}; they hold for every pivotal structure on $\D$.

\begin{theorem}[Gainutdinov--Runkel \cite{GR}]\label{thm:GR}
Let $\D$ be a factorisable pivotal finite tensor category over $\mathbb C$.
\begin{enumerate}[label=\textup{(GR\arabic*)},ref=(GR\arabic*),leftmargin=3.8em]
\item\label{GR1} \cite[(2.11), Lemma~2.4, Cor.~2.12]{GR} For an object $M$, let $\sigma([M])\in\End(\Id_\D)$ be the open Hopf link: $\sigma([M])_X$ is the partial trace over $M$ of the inverse monodromy on $M\otimes X$. Then $\sigma\colon\Gr(\D)\otimes\mathbb C\to\End(\Id_\D)$ is an injective algebra homomorphism. For $V\in\Pi$ we write $\omega_V(x)=\langle\sigma(x)_V\rangle$; it is a character of $\Gr(\D)$, the \emph{central character} of $V$.
\item\label{GR2} \cite[Lemma~3.8]{GR} If $P$ is projective and $U$ is simple and not projective, then $\sigma([P])_U=0$.
\item\label{GR3} \cite[Lemma~8.1]{GR} If $P$ is projective and $f\in\Jac(\Ec)$, then $\sigma([P])_G\circ f=0$.
\item\label{GR4} \cite[(2.22), (2.25), Remark~2.11]{GR} There are elements $\varphi_M\in\End(\Id_\D)$, depending linearly on $[M]$, and an invertible linear map $\Sop\colon\End(\Id_\D)\to\End(\Id_\D)$ such that $\sigma([M])=\Sop(\varphi_M)$. The map $\Sop$ does not depend on the pivotal structure; $\varphi_M$ and $\sigma$ do.
\item\label{GR5} \cite[Prop.~6.5, Cor.~6.6, (7.5)]{GR} For $U\in\Irr(\D)$ and $W\in\Pi$, $(\varphi_U)_W=0$ unless $U=W$. For $Q\in\Pi$, $\varphi_Q=b_Q\,e_Q$ with $b_Q\in\mathbb C^\times$.
\item\label{GR6} \cite[Prop.~7.1, Thm.~8.4]{GR} The Higman ideal $\Hig(\D)\subset\End(\Id_\D)$ equals the span of the $\varphi_P$, $P$ projective, and $\Sop(\Hig(\D))=\Hig(\D)$.
\end{enumerate}
\end{theorem}

The proof of \cite[Thm.~8.4]{GR} uses Corollary~8.2, Lemma~4.5 and Lemma~8.3 of \cite{GR}; it is valid for every pivotal structure. The next result, in contrast, requires a ribbon structure.

\begin{theorem}[Farsad--Gainutdinov--Runkel {\cite[Lemma~5.7]{FGR}}]\label{thm:FGR}
Let $\D$ be a factorisable ribbon finite tensor category over $\mathbb C$, and form $\varphi$ with the pivotal structure $u\theta$ defined by the ribbon twist $\theta$ and the Drinfeld morphism $u$. Then $\Sop(\Sop(\varphi_M))=\varphi_{M^*}$ for every object $M$.
\end{theorem}

Gainutdinov and Runkel also use Theorem~\ref{thm:FGR} in the proof of \cite[Prop.~8.8]{GR}, which is stated for pivotal $\D$. The ribbon hypothesis is needed there as well; see Remark~\ref{rem:counterex}.

To state Shimizu's theorem, let $\C$ be a finite tensor category, and let $D_\C=(D,\delta)$ be its Radford object, an object of the twisted centre $Z(\Id_\C,(-)^{****})$ with $\delta_X\colon D\otimes X\to X^{****}\otimes D$ \cite[\S4]{Sh2}. By \cite[App.~A]{Sh2}, $\delta$ is the Radford isomorphism of \cite[Thm.~3.3]{ENO04}. When $D=\one$, $\delta$ is an isomorphism of tensor functors $\Id\to(-)^{****}$: the half-braiding axiom for the invertible object $(\one,\delta)$ of $Z(\Id_\C,(-)^{****})$ is monoidality \cite[proof of Thm.~5.3]{Sh2}. Following \cite[Lemma~5.2]{Sh2}, a pivotal structure on a braided category is \emph{ribbon} if it has the form $u\theta$ for a twist $\theta$; this is the pivotal structure of the ribbon category used in \cite[Rem.~3.5, \S5]{FGR}.

\begin{theorem}[Shimizu {\cite[Def.~5.1, Lemma~5.2, Thm.~5.3 with (5.7), Thm.~5.4]{Sh2}}]\label{I7}
Let $\C$ be a finite tensor category with $D\cong\one$, and let $j$ be a pivotal structure on $\C$ such that $j_X^{**}\circ j_X=\delta_X$ for all $X$; that is, $\C$ is spherical in the sense of \cite{DSS}. Then the pivotal structure of $Z(\C)$ induced by $j$, denoted $\Theta(\one,j)$ in \cite[Thm.~5.3]{Sh2}, is a ribbon pivotal structure. In other words, $Z(\C)$ is ribbon with this pivotal structure.
\end{theorem}

We also use the converse direction of Shimizu's classification \cite[Thm.~5.10]{Sh2}: $Z(\C)$ admits a ribbon structure if and only if there is an invertible object $\beta$ of $Z(\Id_\C,(-)^{**})$ with $\beta^{**}\otimes\beta\cong D_\C$.

Finally, we use the following result of Bulacu and Caenepeel. Let $H$ be a finite-dimensional quasi-Hopf algebra, and define
\[
p_R=p^1\otimes p^2=x^1\otimes x^2\beta S(x^3),\qquad q_R=q^1\otimes q^2=X^1\otimes S^{-1}(\alpha X^3)X^2,
\]
as in \cite[(2.16)]{BC}. A \emph{Frobenius system} for an algebra $A$ is a pair $(\phi,\Omega)$ with $\phi\in A^*$ and $\Omega=\Omega^1\otimes\Omega^2\in A\otimes A$ such that $a\Omega^1\otimes\Omega^2=\Omega^1\otimes\Omega^2a$ for all $a\in A$ and
\[
\phi(\Omega^1)\Omega^2=1=\phi(\Omega^2)\Omega^1
\]
\cite[\S4]{BC}. Bulacu and Caenepeel normalise $\varepsilon(\alpha)=\varepsilon(\beta)=1$ \cite[\S2]{BC}; this is achieved by the rescaling $(\alpha,\beta)\mapsto(c\alpha,c^{-1}\beta)$, $c\in\mathbb C^\times$, which preserves the axioms of a quasi-Hopf algebra.

\begin{theorem}[Bulacu--Caenepeel {\cite[Prop.~4.1]{BC}}]\label{thm:BC}
Let $H$ be a finite-dimensional quasi-Hopf algebra and $t$ a nonzero left integral of $H$. There is a left cointegral $\lambda\in H^*$ in the sense of Hausser and Nill with $\lambda(S^{-1}(t))=1$. For every such $\lambda$, the pair
\[
\big(\lambda\circ S^{-1},\ \Omega\big),\qquad \Omega=q^1t_1p^1\otimes S(q^2t_2p^2),
\]
is a Frobenius system for $H$.
\end{theorem}

The proof in \cite{BC} rests on the Hausser--Nill isomorphism $H^*\to H$ of \cite[(3.11)]{BC} and on \cite[Thm.~3.6]{BC}.

\subsection{Standard facts}

We use the following standard facts about finite tensor categories.

\begin{enumerate}[label=\textup{(I\arabic*)},ref=(I\arabic*),leftmargin=3.2em]
\item\label{I1} \cite[Thm.~2.17]{EO} $\Ext^1(\one,\one)=0$ in a finite tensor category over a field of characteristic $0$. Consequently an object all of whose composition factors are $\one$ is a direct sum of copies of $\one$.
\item\label{I2} \cite[Thm.~3.47, Prop.~2.19]{EO} For a tensor subcategory $\mathcal B\subset\D$, $\FPdim\D/\FPdim\mathcal B$ is an algebraic integer, and $\FPdim\mathcal B=\FPdim\D$ implies $\mathcal B=\D$.
\item\label{I3} \cite[Thm.~2.5]{EO} A surjective tensor functor between finite tensor categories maps projective objects to projective objects.
\item\label{I4} \cite[Thm.~3.3]{ENO04} There is a natural isomorphism of tensor functors $(-)^{**}\cong D\otimes{}^{**}(-)\otimes D^{-1}$.
\item\label{I5} \cite[Prop.~4.4]{ENO04}, \cite[Thm.~1.1]{Sh} The Drinfeld centre $Z(\C)$ of a finite tensor category is factorisable, and $\FPdim Z(\C)=\FPdim(\C)^2$ \cite[Thm.~7.16.6]{EGNO}. The forgetful functor $Z(\C)\to\C$ is a surjective tensor functor, so objects of $Z(\C)$ have the Frobenius--Perron dimensions of their images. If $\C$ is pivotal, so is $Z(\C)$, and the forgetful functor is pivotal.
\item\label{I6} \cite[\S2.4]{EO} The regular object $R=\bigoplus_UP_U^{\oplus d_U}$ satisfies $[X][R]=d_X[R]$ in $\Gr(\D)$ for every object $X$.
\item\label{I8} \cite[Lemma~2.10, Def.~2.12]{EO} The distinguished invertible object is dual to the socle of $P_\one$. Hence a finite tensor category is unimodular if and only if $\mathrm{soc}(P_\one)\cong\one$.
\end{enumerate}

\section{Characters and simple projective objects}\label{sec:chars}

We now carry out Step~1 of the outline: the characters with nonzero formal codegree are the central characters of the simple projective objects. Throughout the section, $\D$ is factorisable and pivotal, and $N=\FPdim\D$. For a character $\chi$ of $\Gr(\D)$ put
\[
E_\chi=\sum_{U\in\Irr(\D)}\chi(U^*)\,[P_U]\in\Gr(\D)\otimes\mathbb C,\qquad
f_\chi=\sum_{U,W}\chi(U^*)\,C_{UW}\,\chi(W)=\chi(E_\chi).
\]
For $\chi=\FP$ we get $E_\FP=\sum_Ud_U[P_U]=[R]$ and $f_\FP=\sum_Ud_Up_U=N$. In the semisimple case $f_\chi$ is the formal codegree of $\chi$.

\begin{lemma}\label{lem:eigen}
For every $x\in\Gr(\D)$ we have $x\,E_\chi=\chi(x)\,E_\chi$. More precisely, let $K_0(\D)$ be the Grothendieck group of projective objects, with basis $\{P_U\}$. Then $\widetilde E_\chi=\sum_U\chi(U^*)\{P_U\}$ satisfies $[X]\widetilde E_\chi=\chi(X)\widetilde E_\chi$, and $E_\chi$ is its image under the Cartan map.
\end{lemma}
\begin{proof}
The object $X\otimes P_U$ is projective, so $X\otimes P_U\cong\bigoplus_WP_W^{\oplus m_W}$. By rigidity,
\[
m_W=\dim\Hom(X\otimes P_U,W)=\dim\Hom(P_U,X^*\otimes W)=[X^*\otimes W:U],
\]
where left and right duals are identified by the pivotal structure. Hence
\[
[X]\widetilde E_\chi=\sum_W\Big(\sum_U[X^*\otimes W:U]\,\chi(U^*)\Big)\{P_W\}=\sum_W\chi\big([X^*\otimes W]^*\big)\{P_W\},
\]
and $[X^*\otimes W]^*=[W^*][X^{**}]=[W^*][X]$.
\end{proof}

\begin{proposition}\label{prop:chars}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item If $f_\chi\neq0$, then there is exactly one $V\in\Pi$ with $\omega_V=\chi$, and $\sigma(E_\chi)=f_\chi\,e_V$.
\item For every $V\in\Pi$ we have $f_{\omega_V}\neq0$.
\end{enumerate}
Thus $V\mapsto\omega_V$ is a bijection from $\Pi$ onto the set of characters $\chi$ with $f_\chi\neq0$.
\end{proposition}
\begin{proof}
Let $A=\Gr(\D)\otimes\mathbb C$, and write $A=\bigoplus_\psi A_\psi$ for its decomposition into local factors, indexed by its characters $\psi$. Let $1_\psi$ be the unit of $A_\psi$.

(a) By Lemma~\ref{lem:eigen}, $\pi_\chi=E_\chi/f_\chi$ is an idempotent with $x\pi_\chi=\chi(x)\pi_\chi$ for all $x$. So $\sigma(\pi_\chi)$ is an idempotent of $\End(\Id_\D)\cong\bigoplus_BZ(\Ec_B)$, nonzero by~\ref{GR1}. Its component in each local algebra $Z(\Ec_B)$ is $0$ or $1$. Suppose first that $B$ does not consist of a simple projective object. Since $\pi_\chi$ is a combination of classes of projective objects, \ref{GR2} shows that the residue $\langle\sigma(\pi_\chi)_U\rangle$, $U\in B$, vanishes; so the component is $0$. For $V\in\Pi$ the component is $\omega_V(\pi_\chi)\in\{0,1\}$. The identity $\omega_V(\pi_\chi)\omega_V(x)=\omega_V(x\pi_\chi)=\chi(x)\omega_V(\pi_\chi)$ shows that $\omega_V(\pi_\chi)=1$ if and only if $\omega_V=\chi$. Hence
\[
\sigma(\pi_\chi)=\sum_{V\in\Pi,\ \omega_V=\chi}e_V\neq0 .
\]
Uniqueness of $V$ follows from the proof of (b): each such $V$ satisfies $e_V=\sigma(1_\chi)$.

(b) Let $V\in\Pi$ and $\chi=\omega_V$. By~\ref{GR5} and~\ref{GR6}, $e_V=b_V^{-1}\varphi_V$ lies in $\Hig(\D)=\Sop(\Hig(\D))$. So $e_V=\Sop(h)$ with $h=\sum_Ua_U\varphi_{P_U}$, that is, $e_V=\sigma(y)$ with $y=\sum_Ua_U[P_U]$, by~\ref{GR4}. Since $\sigma(x)e_V=\omega_V(x)e_V$, injectivity of $\sigma$ shows that $y$ is an idempotent with $xy=\chi(x)y$ for all $x$. Then $y$ is a nonzero idempotent of the local algebra $A_\chi$, so $y=1_\chi$, and $A_\chi=A_\chi y=\mathbb Cy$. In particular $e_V=\sigma(1_\chi)$, which proves the uniqueness in (a).

Let $\mathcal K=K_0(\D)\otimes\mathbb C$, with basis $\{P_U\}$. It is an $A$-module, and the Cartan map $c\colon\mathcal K\to A$ is a map of $A$-modules. The pairing $\langle[X],\{P\}\rangle=\dim\Hom(P,X)$ is perfect and satisfies $\langle xz,k\rangle=\langle z,x^*k\rangle$. So $\mathcal K\cong A^\vee$, with $x$ acting by the transpose of multiplication by $x^*$. Since $*$ is a ring automorphism of the commutative ring $A$, the generalised $\chi$-eigenspace $\mathcal K_\chi=1_\chi\mathcal K$ has dimension $\dim A_{\chi\circ *}=\dim A_\chi=1$. Hence $\mathcal K_\chi=\mathbb C\widetilde E_\chi$; here $\widetilde E_\chi\neq0$, since its coefficient of $\{P_\one\}$ is $1$. Write $y=c(\tilde y)$. Then $y=1_\chi y=c(1_\chi\tilde y)\in c(\mathcal K_\chi)=\mathbb C\,E_\chi$. As $y\neq0$, we have $E_\chi=\nu y$ with $\nu\neq0$, and $f_\chi=\chi(E_\chi)=\nu\chi(y)=\nu\neq0$.
\end{proof}

\begin{definition}
By Proposition~\ref{prop:chars} applied to $\chi=\FP$, for which $f_\FP=N\neq0$, there is a unique $Q_0\in\Pi$ with $\omega_{Q_0}=\FP$, and $\sigma([R])=N\,e_{Q_0}$. Put $d_0=\FPdim Q_0$. For $V\in\Pi$ write $f_V=f_{\omega_V}$, which is nonzero.
\end{definition}

\begin{remark}
This gives a proof of \cite[Thm.~3.4]{GR} in characteristic~$0$, the existence of a simple projective object, in which a particular simple projective object $Q_0$ is singled out. Note that $Q_0\neq\one$ unless $\D$ is semisimple. In $\Rep u_q(\mathfrak{sl}_2)$ with $q^3=1$, a factorisable category of Frobenius--Perron dimension $27$, the object $Q_0$ is the Steinberg module.
\end{remark}

\begin{example*}
In $\Rep u_q(\mathfrak{sl}_2)$, $q^3=1$, the simple objects are $\one$, $V_2$ and the Steinberg module $St$, of dimensions $1,2,3$, and $\Pi=\{St\}$. The characters of $\Gr$ send $V_2$ to a root of $x^3-3x-2=(x-2)(x+1)^2$. The character with $V_2\mapsto-1$ sends $St$ to $0$, and its local factor in $A$ is $2$-dimensional. On the block $\{\one,V_2\}$ the Cartan matrix is $\left(\begin{smallmatrix}2&2\\2&2\end{smallmatrix}\right)$, so this character has $f=0$, in accordance with Proposition~\ref{prop:chars}.
\end{example*}

\section{An identity for simple projective objects in ribbon categories}\label{sec:identity}

This section proves Theorem~B. Here, and wherever Theorem~\ref{thm:identity} is used, $\D$ is assumed to be \emph{ribbon}, and $\sigma$ and $\varphi$ are formed with the pivotal structure of the ribbon structure, so that Theorem~\ref{thm:FGR} applies.

\begin{theorem}\label{thm:identity}
Let $\D$ be factorisable and ribbon. For all $V,W\in\Pi$,
\[
\omega_V(W^*)\,b_Vb_W=f_V\,\omega_W(V^*).
\]
Consequently, for every $V\in\Pi$,
\[
N\,\omega_V(Q_0^*)^2=f_V\,d_V^2 .
\]
In particular $\omega_V(Q_0^*)\neq0$.
\end{theorem}
\begin{proof}
Let $\chi=\omega_V$. By Proposition~\ref{prop:chars}, $\sigma(E_\chi)=f_V e_V$. We apply $\Sop^{-1}$, using~\ref{GR4} and Theorem~\ref{thm:FGR}. On the left, $\Sop^{-1}\sigma(E_\chi)=\sum_U\chi(U^*)\varphi_{P_U}$. On the right, $e_V=b_V^{-1}\varphi_V$; and $\Sop^2(\varphi_{V^*})=\varphi_{V^{**}}=\varphi_V$ gives $\Sop^{-1}(\varphi_V)=\Sop(\varphi_{V^*})=\sigma([V^*])$. Thus
\[
\sum_U\chi(U^*)\,\varphi_{P_U}=\frac{f_V}{b_V}\,\sigma([V^*]).
\]
We evaluate both sides at $W\in\Pi$. Since $\varphi_{P_U}=\sum_XC_{UX}\varphi_X$, \ref{GR5} gives $\langle(\varphi_{P_U})_W\rangle=C_{UW}b_W=\delta_{UW}b_W$. So $\chi(W^*)b_W=f_Vb_V^{-1}\omega_W(V^*)$, which is the first claim.

For the second claim, take $W=Q_0$ in the first: $\omega_V(Q_0^*)\,b_Vb_{Q_0}=f_Vd_V$. Then take the pair $(Q_0,V)$ in place of $(V,W)$: $d_V\,b_{Q_0}b_V=N\omega_V(Q_0^*)$. Multiplying the first of these equations by $d_V$ and substituting the second gives the identity.
\end{proof}

The identity does not depend on the normalisation of the $b_Q$. If $\Sop^2(\varphi_M)=c\,\varphi_{M^*}$ with a constant $c$ instead, the constant cancels in the proof. In a pseudo-unitary modular fusion category, where $Q_0=\one$, the identity reads $\dim\C=f_V\dim(V)^2$. In the non-pseudo-unitary Yang--Lee category, with simple objects $\one,X$, $X\otimes X\cong\one\oplus X$, the object $Q_0$ is $X$; with $\phi=\frac{1+\sqrt5}2$, $\phi'=\frac{1-\sqrt5}2$ and $N=1+\phi^2$, the identity reads $N\phi'^2=1+\phi'^2$ for $V=\one$ (true since $\phi\phi'=-1$) and $N\phi^2=N\phi^2$ for $V=X$.

\begin{remark}\label{rem:counterex}
The ribbon hypothesis in Theorem~\ref{thm:identity} is needed. Let $\D=Z(\Vec_{\mathbb Z/3})=\Vec_{\mathbb Z/3\times\mathbb Z/3}$, with the pivotal structure induced by $j_g=\upsilon(g)$ for a non-trivial character $\upsilon$ of $\mathbb Z/3$; this pivotal structure is not spherical. Write $V=(g,\chi)$, and let the monodromy be $m(V,W)=\chi(g_W)\psi(g_V)$ for $W=(g_W,\psi)$. One finds $\omega_V(M)=m(M,V)^{-1}\upsilon(g_M)^{\pm1}$, $Q_0=(0,\upsilon^{\pm1})$, $f_V=9$, $d_V=1$, and
\[
N\omega_V(Q_0^*)^2=9\,\upsilon(g_V)^{\pm2}\neq9 .
\]
So Theorem~\ref{thm:identity}, and hence also $\Sop^2(\varphi_M)=\varphi_{M^*}$, fail for this factorisable pivotal category.

The variant $N\omega_V(Q_0)\omega_V(Q_0^*)=f_Vd_V^2$ of the identity does hold in this example. For an arbitrary pivotal structure it can be derived from the symmetry of the modified trace \cite[(8.24), Lemma~4.5]{GR} together with the statement $\Sop^2(e_V)=e_{V^*}$, for block idempotents $e_V$ of simple projective objects, which does not involve the pivotal structure. We know no reference for the latter statement outside the ribbon case. Let $\mathsf t$ denote the modified trace and put $\tau_V=\mathsf t_V(\mathrm{id}_V)$. The symmetry alone gives only the relation
\[
f_V\tau_V\,\omega_W(V^*)=f_W\tau_{W'}\,\omega_V(W'),
\]
where $W'\in\Pi$ is defined by $\omega_{W'}=\omega_W\circ{}^*$; this relation does not imply the identity.
\end{remark}

\section{Phase functions, the norm argument and the count}\label{sec:count}

This section carries out Step~3 of the outline, which turns Theorem~\ref{thm:identity} into a contradiction with non-semisimplicity under a coprimality hypothesis. Let $\Kk\subset\mathbb C$ be a Galois number field containing all values of all characters of $\Gr(\D)$, let $n_\Kk=[\Kk:\mathbb Q]$, and let $\OO_\Kk$ be its ring of integers.

\begin{lemma}\label{lem:bounds}
Let $\psi$ be a character of $\Gr(\D)$. Then the values $\psi(X)$ are algebraic integers, $|\psi(X)|\le d_X$ for every object $X$, and $|f_\psi|\le N$. For $\tau\in\mathrm{Gal}(\Kk/\mathbb Q)$, $\tau\circ\psi$ is a character with $f_{\tau\circ\psi}=\tau(f_\psi)$.
\end{lemma}
\begin{proof}
The vector $(\psi(U))_U$ is an eigenvector, with eigenvalue $\psi(X)$, of the nonnegative integer matrix $L_X=(N_{XU}^W)_{U,W}$ of multiplication by $[X]$. This matrix has the positive eigenvector $(d_U)$ with eigenvalue $d_X$. So $\psi(X)$ is an algebraic integer and $|\psi(X)|\le\rho(L_X)=d_X$, where $\rho$ denotes the spectral radius. Then
\[
|f_\psi|\le\sum_{U,W}d_UC_{UW}d_W=\sum_Ud_Up_U=N.
\]
The last claim holds because the $C_{UW}$ are integers.
\end{proof}

\begin{definition}
A \emph{phase function} on $\D$ is a map $\xi\colon\Irr(\D)\to\mathbb C^\times$ that is constant on blocks and satisfies $\xi(Z)=\xi(X)\xi(Y)$ whenever $Z$ is a composition factor of $X\otimes Y$. Then $\xi(\one)=1$, and $\xi(X^*)=\xi(X)^{-1}$ because $\one$ is a quotient of $X^*\otimes X$. The phase functions form an abelian group $\Xi=\Xi(\D)$ under pointwise multiplication. An object $V\in\Pi$ is \emph{of phase type} if $\omega_V=\xi\cdot\FP$ for a phase function $\xi$; we then write $\xi=\xi_V$.
\end{definition}

\begin{lemma}\label{lem:phase}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item If $\xi$ is a phase function and $\psi$ a character, then $\xi\psi$ is a character and $f_{\xi\psi}=f_\psi$. In particular $f_{\xi\FP}=N$, so $\xi\FP=\omega_V$ for a unique $V\in\Pi$. Hence $\Xi$ is finite and the map $\xi\mapsto V$ is injective.
\item If $|f_\psi|=N$, then $\psi=\xi\FP$ for a phase function $\xi$ with $|\xi|=1$, and $f_\psi=N$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) We have
\[
(\xi\psi)(X)\,(\xi\psi)(Y)=\xi(X)\xi(Y)\sum_ZN_{XY}^Z\psi(Z)=\sum_ZN_{XY}^Z\xi(Z)\psi(Z).
\]
If $C_{UW}\neq0$, then $U$ and $W$ lie in one block, so $\xi(U^*)\xi(W)=\xi(U)^{-1}\xi(U)=1$. Hence $f_{\xi\psi}=f_\psi$. The remaining assertions follow from Proposition~\ref{prop:chars}.

(b) Equality in $|f_\psi|\le\sum d_UC_{UW}d_W$ forces, for every pair with $C_{UW}>0$, that $|\psi(U^*)|=d_U$ and $|\psi(W)|=d_W$, and that all products $\psi(U^*)\psi(W)$ with $C_{UW}>0$ have the same argument. As $C_{UU}\ge1$, we get $\psi(U)=\xi(U)d_U$ with $|\xi(U)|=1$ for all $U$. Equality in
\[
\Big|\sum_ZN_{XY}^Z\xi(Z)d_Z\Big|\le\sum_ZN_{XY}^Zd_Z=d_Xd_Y
\]
forces $\xi(Z)=\xi(X)\xi(Y)$ for all $Z$ in $X\otimes Y$. So $\xi(U^*)=\xi(U)^{-1}$, and the diagonal terms $\psi(U^*)\psi(U)C_{UU}=d_U^2C_{UU}$ are positive. Therefore the common argument is $0$: $\xi(U)^{-1}\xi(W)=1$ whenever $C_{UW}>0$. Thus $\xi$ is constant on blocks, and $f_\psi=N$.
\end{proof}

The norm argument is the following.

\begin{proposition}\label{prop:norm}
Let $\D$ be factorisable, ribbon and integral, and let $V\in\Pi$. Let $c$ be a positive divisor of $N$ such that $f_V/c$ is an algebraic integer and $\gcd(d_V,N/c)=1$. Then $V$ is of phase type, $f_V=N$, and $d_V=d_0$.
\end{proposition}
\begin{proof}
Put $y_V=f_V/c$, an element of $\OO_\Kk$, and note that $\omega_V(Q_0^*)\in\OO_\Kk$ by Lemma~\ref{lem:bounds}. Theorem~\ref{thm:identity} gives
\[
(N/c)\,\omega_V(Q_0^*)^2=y_V\,d_V^2.
\]
Taking norms,
\[
(N/c)^{n_\Kk}\,\Nm\big(\omega_V(Q_0^*)\big)^2=\Nm(y_V)\,d_V^{2n_\Kk},
\]
so $(N/c)^{n_\Kk}$ divides the rational integer $\Nm(y_V)$, which is nonzero by Proposition~\ref{prop:chars}(b). By Lemma~\ref{lem:bounds}, $|\tau(y_V)|=|f_{\tau\circ\omega_V}|/c\le N/c$ for all $\tau\in\mathrm{Gal}(\Kk/\mathbb Q)$, so $|\Nm(y_V)|\le(N/c)^{n_\Kk}$. Hence $|\tau(y_V)|=N/c$ for all $\tau$. In particular $|f_V|=N$, and Lemma~\ref{lem:phase}(b) applies. Finally, $N\big(\xi_V(Q_0^*)d_0\big)^2=Nd_V^2$ gives $d_V=d_0$.
\end{proof}

The count in $Q_0\otimes Q_0^*$ is the step at which the unit object is shown to be projective.

\begin{theorem}\label{thm:count}
Let $\D$ be factorisable, pivotal, integral and not semisimple, and suppose that every $V\in\Pi$ is of phase type. Then $N_\Xi=N/|\Xi|$ is a positive integer, and $\gcd(d_0,N_\Xi)\neq1$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:phase}(a), $\xi\mapsto V_\xi$ is a bijection $\Xi\to\Pi$ with $\omega_{V_\xi}=\xi\FP$. For $\xi\in\Xi$,
\[
E_{\xi\FP}=\sum_U\xi(U)^{-1}d_U[P_U],
\]
and Proposition~\ref{prop:chars} gives $\sigma(E_{\xi\FP})=Ne_{V_\xi}$. For each $U$, the map $\xi\mapsto\xi(U)$ is a character of the finite abelian group $\Xi$. So by orthogonality
\[
E_\Xi:=\frac1{|\Xi|}\sum_{\xi\in\Xi}E_{\xi\FP}=\sum_{U\in\D_1}d_U[P_U],\qquad \D_1=\{U:\xi(U)=1\text{ for all }\xi\in\Xi\},
\]
and $\sigma(E_\Xi)=N_\Xi\,e_\Pi$, where $e_\Pi=\sum_{V\in\Pi}e_V$.

Let $y=[Q_0\otimes Q_0^*]$. Consider a block $B$ not consisting of a simple projective object. The component of $\sigma([Q_0^*])$ in $Z(\Ec_B)$ acts by zero on every simple $\Ec$-module by~\ref{GR2}, so it lies in $\Jac(\Ec)$. Then $\sigma([Q_0])\sigma([Q_0^*])$ has zero component in $Z(\Ec_B)$, by~\ref{GR3}. For $V\in\Pi$ we have $\omega_V(y)=\xi_V(Q_0)\xi_V(Q_0^*)d_0^2=d_0^2$. Hence $\sigma(y)=d_0^2e_\Pi=\frac{d_0^2}{N_\Xi}\sigma(E_\Xi)$, and injectivity of $\sigma$ gives
\begin{equation}\label{eq:Q0Q0}
[Q_0\otimes Q_0^*]=\frac{d_0^2}{N_\Xi}\,E_\Xi\qquad\text{in }\Gr(\D)\otimes\mathbb C.
\end{equation}
Applying $\FP$ gives $\FPdim(E_\Xi)=N_\Xi$. As $\FPdim(E_\Xi)=\sum_{U\in\D_1}d_Up_U$, the number $N_\Xi$ is a positive integer.

Suppose now that $\gcd(d_0,N_\Xi)=1$. We compare the coefficients of $[\one]$ in~\eqref{eq:Q0Q0}. Put $\ell=\sum_{U\in\D_1}d_UC_{U\one}$; then $\ell\ge d_\one C_{\one\one}\ge1$, and
\[
N_\Xi\,[Q_0\otimes Q_0^*:\one]=d_0^2\,\ell .
\]
Since $\gcd(d_0,N_\Xi)=1$, we get $N_\Xi\mid\ell$. On the other hand,
\[
\ell\le\sum_{U\in\D_1}d_U\sum_XC_{UX}d_X=N_\Xi,
\]
with equality only if $C_{UX}=0$ for all $U\in\D_1$ and $X\neq\one$. So equality holds. For $U=\one$ it says that all composition factors of $P_\one$ are $\one$. By~\ref{I1}, $P_\one$ is a direct sum of copies of $\one$; hence $P_\one=\one$ and $\D$ is semisimple, a contradiction.
\end{proof}

\begin{corollary}\label{cor:coprime}
Let $\D$ be factorisable, ribbon and integral, and suppose that $\gcd(d_V,N)=1$ for every $V\in\Pi$. Then $\D$ is semisimple.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:norm} with $c=1$ shows that every $V\in\Pi$ is of phase type. Then $N_\Xi=N/|\Xi|$ divides $N$, which is prime to $d_0$. This contradicts Theorem~\ref{thm:count} unless $\D$ is semisimple.
\end{proof}

\begin{remark*}
In the setting of Theorem~\ref{thm:count}, the proof gives the formula~\eqref{eq:Q0Q0} for the class of $Q_0\otimes Q_0^*$. In $\Rep u_q(\mathfrak{sl}_2)$ with $q^3=1$, where $\Pi=\{St\}$, $\Xi=1$ and $N_\Xi=27$, it reads $[St\otimes St]=\frac13[R]=[P_\one]+[St]$, which is correct; there $\gcd(d_0,N_\Xi)=3$, in accordance with Theorem~\ref{thm:count}.
\end{remark*}

\section{Preliminaries on a non-semisimple category of prime dimension}\label{sec:prelim}

We now turn to the category $\C$ of Theorem~A$'$ and record the consequences of primality that do not require a pivotal structure. From now on $\C$ is integral, $\FPdim\C=p$ is an odd prime, and $\C$ is not semisimple; by Theorem~\ref{thm:integral}, integrality is automatic when $\FPdim\C=p$. The case $p=2$ is elementary: if $\C$ is not semisimple, then $p_\one\ge2$ forces $\Irr\C=\{\one\}$, which contradicts~\ref{I1}. No pivotality is assumed in this section.

\begin{lemma}\label{lem:prelim}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item The unit $\one$ is the only invertible object of $\C$. Hence $D\cong\one$, and by~\ref{I4} there is an isomorphism of tensor functors $\gamma\colon\Id_\C\to T^2$, where $T=(-)^{**}$.
\item The group $\Aut_\otimes(\Id_\C)$ is trivial.
\item For every object $X$ we have $T(\gamma_X)=\gamma_{T(X)}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The invertible objects form a tensor subcategory $\Vec_\Gamma^\omega$ for a finite group $\Gamma$, and $p/|\Gamma|$ is an algebraic integer by~\ref{I2}. If $|\Gamma|=p$, then $\Vec_\Gamma^\omega=\C$ by~\ref{I2}, so $\C$ is semisimple. Hence $\Gamma=1$. Since $D\cong\one$, \ref{I4} provides an isomorphism of tensor functors $X^{**}\cong{}^{**}X$, and hence $X^{****}\cong X$ as tensor functors.

(b) Let $a\in\Aut_\otimes(\Id_\C)$. The objects $(\one,a)$ of $Z(\C)$ are invertible and pairwise non-isomorphic, so $\Aut_\otimes(\Id_\C)$ is finite. Thus $a$ has finite order, and every $a_X$ is semisimple. For simple $X$ let $a(X)$ be the scalar by which $a_X$ acts. By naturality and monoidality, $a(Z)=a(X)a(Y)$ for every composition factor $Z$ of $X\otimes Y$. Moreover $a$ is constant on blocks: on $P_U$, $a$ acts by a scalar plus a nilpotent element of the local ring $\End(P_U)$, and the nilpotent part induces zero on simple subquotients. So $a\FP$ is a character of $\Gr(\C)$.

For each $j$ such that $a^j\neq1$ on simple objects, $a^j\FP\neq\FP$. Since $[R]$ is an $\FP$-eigenvector by~\ref{I6}, applying the character $a^j\FP$ gives $(a^j\FP)([R])=0$, that is,
\[
\sum_Ua(U)^jd_Up_U=0 .
\]
The values of $a$ on simple objects form a finite subgroup $\Gamma_a\subset\mathbb C^\times$, being closed under products and inverses; let $k$ be its order, so that $a^j=1$ on simple objects if and only if $k\mid j$. For $\zeta\in\Gamma_a$, orthogonality gives
\[
\sum_{a(U)=\zeta}d_Up_U=\frac1k\sum_{j=0}^{k-1}\zeta^{-j}\sum_Ua(U)^jd_Up_U=\frac pk .
\]
So $k\mid p$. If $k=p$, then $\sum_{a(U)=1}d_Up_U=1$. Since $P_\one$ lies in the block of $\one$ and $a(\one)=1$, this forces $p_\one=1$, that is, $\one$ is projective, a contradiction. Thus $a(X)=1$ for all simple $X$. Each $a_X$ is then both unipotent and semisimple, so $a=\mathrm{id}$.

(c) The maps $u_X=\gamma_{T(X)}^{-1}\circ T(\gamma_X)$ form a monoidal automorphism of the tensor functor $T$. Since $T$ is an equivalence, $\Aut_\otimes(T)\cong\Aut_\otimes(\Id_\C)=1$, so $u=\mathrm{id}$.
\end{proof}

\section{The pivotal case}\label{sec:pivotal}

If $\C$ admits a pivotal structure, Steps~1--3 apply to its Drinfeld centre, and this section carries out Step~4 of the outline.

\begin{lemma}\label{lem:spherical}
Suppose that $\C$ (integral, $\FPdim\C=p$ odd, not semisimple) has a pivotal structure $j$. Then $j^{**}\circ j=\delta$ is the Radford isomorphism, and $Z(\C)$ with the pivotal structure induced by $j$ is ribbon.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:prelim}(a), $D\cong\one$, so the Radford isomorphism $\delta$ is an isomorphism of tensor functors $\Id\to(-)^{****}$ (Section~\ref{sec:inputs}). So is $j^{**}\circ j$. Their ratio lies in $\Aut_\otimes(\Id_\C)$, which is trivial by Lemma~\ref{lem:prelim}(b). Now apply Theorem~\ref{I7}.
\end{proof}

\begin{theorem}\label{thm:pivotal}
Let $\C$ be an integral finite tensor category of prime Frobenius--Perron dimension $p$ over $\mathbb C$, and suppose that $\C$ is pivotal. Then $\C$ is semisimple.
\end{theorem}
\begin{proof}
For $p=2$ see the beginning of Section~\ref{sec:prelim}. Let $p$ be odd, and suppose that $\C$ is not semisimple. Let $\D=Z(\C)$ with the pivotal structure induced by $j$, which is ribbon by Lemma~\ref{lem:spherical}. By~\ref{I5}, $\D$ is factorisable, ribbon and integral, of Frobenius--Perron dimension $N=p^2$. It is not semisimple: otherwise $\one_\D$ is projective, and so is its image $\one_\C$, by~\ref{I3}. For $V\in\Pi(\D)$ we have
\[
d_V^2+p_\one\le\sum_Ud_Up_U=p^2,
\]
with $p_\one\ge2$. So $d_V<p$ and $\gcd(d_V,p^2)=1$. Corollary~\ref{cor:coprime} gives a contradiction.
\end{proof}

\section{The pivotal cover and its centre}\label{sec:cover}

For a $\C$ that need not be pivotal, we replace $\C$ by a pivotal $\mathbb Z/2$-equivariantisation and study the invertible object of its centre coming from the sign representation. By Lemma~\ref{lem:prelim}, the pair $(T,\gamma)$ is an action of $\mathbb Z/2$ on $\C$ by tensor autoequivalences. Let $\tC=\C^{\mathbb Z/2}$ be the equivariantisation. Its objects are pairs $(X,u)$ with $u\colon X\xrightarrow{\sim}X^{**}$ and $u^{**}\circ u=\gamma_X$, and its morphisms are morphisms $f$ with $u'f=f^{**}u$. The tensor product is $(X,u)\otimes(Y,v)=(X\otimes Y,u\otimes v)$, using $X^{**}\otimes Y^{**}=(X\otimes Y)^{**}$; this requires $\gamma$ to be monoidal. Duals are $(X,u)^*=(X^*,(u^*)^{-1})$.

Let $\Res\colon\tC\to\C$ be the forgetful functor. Let $\Ind(X)=(X\oplus X^{**},u_{\Ind})$, where $u_{\Ind}\colon X\oplus X^{**}\to X^{**}\oplus X^{****}$ sends $X$ to $X^{****}$ by $\gamma_X$ and $X^{**}$ to $X^{**}$ by the identity. The condition $u_{\Ind}^{**}u_{\Ind}=\gamma$ uses $\gamma_X^{**}=\gamma_{X^{**}}$, which is Lemma~\ref{lem:prelim}(c). The functor $\Ind$ is left and right adjoint to $\Res$, and both functors are exact.

\begin{proposition}\label{prop:cover}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item The category $\tC$ is an integral finite tensor category, $\FPdim\tC=2p$, and $\tC$ is not semisimple.
\item The maps $j_{(X,u)}=u$ form a pivotal structure on $\tC$.
\item The object $\sgn=(\one,-\mathrm{id}_\one)$ is invertible, $\sgn\otimes(X,u)=(X,-u)$, and $\dim_j(\sgn)=-1$.
\item If $Y\in\Irr(\tC)$ satisfies $\sgn\otimes Y\cong Y$, then $\FPdim Y$ is even. Consequently, every object $M$ of $\tC$ with $\sgn\otimes M\cong M$ has even Frobenius--Perron dimension.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Since $\Res$ is a tensor functor, we have $\FPdim(X,u)=\FPdim X$. The functor $\Ind$ preserves projective objects, because its right adjoint $\Res$ is exact. For $Y\in\Irr\tC$ we have
\[
\dim\Hom(\Ind R,Y)=\dim\Hom(R,\Res Y)=\FPdim Y.
\] So $\Ind(R)$ is the regular object of $\tC$, and $\FPdim\tC=\FPdim\Ind(R)=2p$. If $\tC$ were semisimple, $\one_{\tC}$ would be projective, and so would $\Res(\one_{\tC})=\one$, since $\Res$ has the exact right adjoint $\Ind$.

(b) The map $u\colon(X,u)\to(X^{**},u^{**})=(X,u)^{**}$ is a morphism of $\tC$, because $u^{**}\circ u=u^{**}\circ u$. Naturality and monoidality are built into the definitions.

(c) This follows directly from the definitions.

(d) Let $Y=(X,u)$ be simple. The isomorphism $u$ carries the socle of $X$ onto the socle of $X^{**}$, so the socle of $X$ is a subobject of $Y$ in $\tC$; hence $X$ is semisimple. For $Z\in\Irr\C$, $u$ maps the $Z$-isotypic part of $X$ onto the $Z$-isotypic part of $T(X)$, which is $T$ of the $TZ$-isotypic part of $X$. So the sum of the $Z$- and $TZ$-isotypic parts is a subobject of $Y$. Hence there are two cases.

In the first case $X\cong Z^{\oplus m}\oplus(TZ)^{\oplus m}$ with $TZ\not\cong Z$, and $\FPdim Y=2m\,d_Z$ is even.

In the second case $X\cong Z\otimes V_0$ with $TZ\cong Z$ and $V_0$ a vector space. Choose $u_0\colon Z\to TZ$ with $T(u_0)u_0=\gamma_Z$; such a $u_0$ is obtained by rescaling any isomorphism by a square root of the scalar $T(u_0)u_0\gamma_Z^{-1}$. Then $u=u_0\otimes A$ with $A\in GL(V_0)$, and $u^{**}u=\gamma_X$ means $A^2=1$. The $\pm1$-eigenspaces of $A$ give subobjects, so $\dim V_0=1$ and $Y=(Z,\pm u_0)$. Then $\sgn\otimes Y=(Z,\mp u_0)\not\cong Y$, since a morphism $(Z,u_0)\to(Z,-u_0)$ is a scalar $c$ with $-u_0c=cu_0$.

This proves the first claim. For $M$ with $\sgn\otimes M\cong M$, the multiset of composition factors of $M$ is stable under $\sgn\otimes-$. Its free orbits $\{Y,\sgn\otimes Y\}$ contribute $2d_Y$, and its fixed points have even dimension.
\end{proof}

Let $\Zc=Z(\tC)$. By~\ref{I5} it is factorisable, pivotal (with the pivotal structure induced from $\tC$), integral, of Frobenius--Perron dimension $N=4p^2$, and not semisimple, as in the proof of Theorem~\ref{thm:pivotal}. Let $F\colon\Zc\to\tC$ be the forgetful functor.

\begin{lemma}\label{lem:s}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item The identity maps $\sgn\otimes(X,u)=(X,-u)=(X,u)\otimes\sgn$ form a half-braiding on $\sgn$; let $s\in\Zc$ be the resulting object. Then $s\otimes s\cong\one$, $s\not\cong\one$, $c_{s,s}=\mathrm{id}$, and $\dim(s)=-1$.
\item For $X\in\Irr\Zc$ let $\eta(X)$ be the scalar by which the monodromy $c_{X,s}c_{s,X}$ acts on the simple object $s\otimes X$. Then $\eta(X)=\pm1$, $\eta$ is a phase function on $\Zc$, $\eta(s)=1$, and $\omega_V(s)=-\eta(V)$ for every $V\in\Pi(\Zc)$.
\item The phase function $\eta$ is non-trivial; in fact $\eta(Q_0)=-1$. Let $\Zc_\pm$ be the full subcategories of objects all of whose composition factors $X$ have $\eta(X)=\pm1$. Then $\Zc=\Zc_+\oplus\Zc_-$, $s\otimes\Zc_\pm=\Zc_\pm$, $\one,s\in\Zc_+$, $Q_0,Q_0^*\in\Zc_-$, and $C_{UW}=0$ for $U,W$ in different halves. Moreover
\[
\sum_{U\in\Zc_+}d_Up_U=\sum_{U\in\Zc_-}d_Up_U=2p^2 .
\]
\item If $X\in\Zc$ satisfies $s\otimes X\cong X$, then $\FPdim X$ is even.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The half-braiding axioms hold trivially. We have $s\otimes s=(\sgn\otimes\sgn,\dots)\cong(\one,\mathrm{id})$ and $F(s)=\sgn\not\cong\one$. The braiding $c_{s,s}$ is the half-braiding of $s$ at $\sgn$, which is the identity. Since $F$ is pivotal, $\dim s=\dim_j\sgn=-1$.

(b) By the hexagon axioms, the monodromy of $s\otimes s$ with a simple object $X$ is the scalar $\eta(X)^2$; by naturality and $s\otimes s\cong\one$ it is trivial, so $\eta(X)^2=1$. The hexagon axioms and naturality give $\eta(Z)=\eta(X)\eta(Y)$ for $Z$ in $X\otimes Y$. Constancy on blocks follows from naturality on $P_U$, as in the proof of Lemma~\ref{lem:prelim}(b), and $\eta(s)=1$ follows from $c_{s,s}=\mathrm{id}$. Finally, $\sigma([s])_V$ is the partial trace over $s$ of the inverse monodromy, that is, $\eta(V)^{-1}\dim(s)=-\eta(V)$.

(c) We have $\omega_{Q_0}(s)=\FPdim s=1$, so $\eta(Q_0)=-1$ by (b). The decomposition follows from block constancy and multiplicativity of $\eta$. For the dimensions: $\eta\FP$ is a character different from $\FP$, so $(\eta\FP)([R])=0$, that is, $\sum_U\eta(U)d_Up_U=0$.

(d) We have $\sgn\otimes F(X)\cong F(X)$; apply Proposition~\ref{prop:cover}(d).
\end{proof}

\section{Unimodularity of the pivotal cover and a ribbon structure on its centre}\label{sec:U}

This section proves that the pivotal cover is unimodular, which by Shimizu's theorem makes its centre ribbon. In this section $\C$ is moreover \emph{not pivotal}.

\begin{lemma}\label{lem:autcover}
The group $\Aut_\otimes(\Id_{\tC})$ is trivial.
\end{lemma}
\begin{proof}
Let $a\in\Aut_\otimes(\Id_{\tC})$. As in the proof of Lemma~\ref{lem:prelim}(b), $a$ has finite order, its values on simple objects form a cyclic group of some order $k$, the subcategories $\tC_\zeta$ of objects whose composition factors $Y$ satisfy $a(Y)=\zeta$ have $\FPdim\tC_\zeta=2p/k$, and $a=\mathrm{id}$ as soon as $k=1$.

If $k\in\{p,2p\}$, then $\FPdim\tC_1\le2$. Since $\one_{\tC}\in\tC_1$, also $P_{\one_{\tC}}\in\tC_1$, and $P_{\one_{\tC}}$ is not simple. So $\FPdim\tC_1=2$, $\Irr\tC_1=\{\one_{\tC}\}$ and $p_\one=2$, which contradicts~\ref{I1}.

Let $k=2$, so that $\FPdim\tC_1=p$. If $a(\sgn)=1$, then $\langle\one,\sgn\rangle\simeq\Rep(\mathbb Z/2)\subset\tC_1$, and $p/2$ would be an algebraic integer by~\ref{I2}. So $a(\sgn)=-1$, and $\sgn\otimes-$ exchanges $\tC_1$ and $\tC_{-1}$. We claim that $\Res|_{\tC_1}\colon\tC_1\to\C$ is surjective. For $X\in\Irr\C$, let $Y$ be a simple quotient of $\Ind(X)$. Then $\Hom(X,\Res Y)=\Hom(\Ind X,Y)\neq0$, so $X$ is a subobject of $\Res(Y)$. One of $Y,\sgn\otimes Y$ lies in $\tC_1$, and $\Res(\sgn\otimes Y)=\Res(Y)$. Since $\FPdim\tC_1=p=\FPdim\C$, the functor $\Res|_{\tC_1}$ is an equivalence \cite[Prop.~2.20]{EO}. But $\tC_1$ is pivotal, since it inherits the pivotal structure $j$, so $\C$ would be pivotal.
\end{proof}

We next attach a sign to $\C$. Since $T(P_\one)\cong P_{T(\one)}=P_\one$, we may choose an isomorphism $\Psi\colon P_\one\to P_\one^{**}$. It induces scalars $c_{\rm top}$ on $\mathrm{top}(P_\one)=\one$ and $c_{\rm soc}$ on $\mathrm{soc}(P_\one)=\one$, where we use $\one^{**}=\one$. If $\Psi$ is changed by an automorphism of $P_\one$, which is a scalar plus a nilpotent, both scalars are multiplied by the same factor. So
\[
r=c_{\rm soc}/c_{\rm top}
\]
is well defined. Comparing the top and socle scalars of the automorphism $\gamma_{P_\one}^{-1}\Psi^{**}\Psi$ of $P_\one$ gives $c_{\rm soc}^2=c_{\rm top}^2$, so $r=\pm1$.

\begin{lemma}\label{lem:U}
The following are equivalent: \textup{(i)} $\tC$ is unimodular; \textup{(ii)} $\mathrm{soc}(P_{\one_{\tC}})\cong\one_{\tC}$; \textup{(iii)} $r=1$.
\end{lemma}
\begin{proof}
The equivalence of (i) and (ii) is~\ref{I8}. We have $\Ind(P_\one)\cong P_{\one_{\tC}}\oplus P_{\sgn}$ and $\Res(P_{\sgn})=\Res(\sgn\otimes P_{\one_{\tC}})=\Res(P_{\one_{\tC}})$. Hence $\Res(P_{\one_{\tC}})\cong P_\one$, that is, $P_{\one_{\tC}}=(P_\one,\Psi)$ with $\Psi^{**}\Psi=\gamma$, normalised by $c_{\rm top}=1$; indeed the top is $\one_{\tC}=(\one,\mathrm{id})$. The socle of $P_{\one_{\tC}}$ is $(\one,c_{\rm soc})$, which is $\one_{\tC}$ if $c_{\rm soc}=1$ and $\sgn$ if $c_{\rm soc}=-1$.
\end{proof}

We say that $\C$ satisfies \emph{Hypothesis~(U)} if $\tC$ is unimodular, equivalently if $r=1$.

\begin{proposition}\label{prop:ribboncover}
Assume (U). Then the pivotal structure $j_{(X,u)}=u$ of $\tC$ satisfies $j^{**}\circ j=\delta_{\tC}$, the Radford isomorphism of $\tC$, and $\Zc=Z(\tC)$ with the pivotal structure induced by $j$ is ribbon. In particular Theorem~\ref{thm:identity} and Proposition~\ref{prop:norm} apply to $\Zc$ with this pivotal structure, for which $\dim(s)=-1$ by Lemma~\ref{lem:s}(a).
\end{proposition}
\begin{proof}
Under (U), $\delta_{\tC}$ and $j^{**}\circ j$ are isomorphisms of tensor functors $\Id_{\tC}\to(-)^{****}$; on underlying objects, $j^{**}\circ j$ is $\gamma$. Their ratio lies in $\Aut_\otimes(\Id_{\tC})$, which is trivial by Lemma~\ref{lem:autcover}. Now apply Theorem~\ref{I7}.
\end{proof}

Hypothesis~(U) always holds, by the following theorem. Its first assertion is Theorem~C of the introduction.

\begin{theorem}\label{thm:U}
Let $H$ be a finite-dimensional unimodular quasi-Hopf algebra and $t\neq0$ a two-sided integral. Then $S(t)=t$. Consequently, if $\C=\Rep H$ is as in this section, then $r=1$, and Hypothesis~\textup{(U)} holds.
\end{theorem}

Here $\Rep H$ is unimodular in the sense of quasi-Hopf algebras. Indeed, right multiplication on left integrals defines an algebra homomorphism $\mu\colon H\to\mathbb C$, by $th=\mu(h)t$ for every left integral $t$, and $H$ is unimodular if and only if $\mu=\varepsilon$ \cite[(3.8)]{BC}. The one-dimensional module $\mathbb C_\mu$ is an invertible object of $\Rep H$: for a one-dimensional object $X$, the coevaluation $\one\to X\otimes X^*$ is a nonzero map between one-dimensional objects, hence an isomorphism. By Lemma~\ref{lem:prelim}(a), $\one$ is the only invertible object of $\C$, so $\mathbb C_\mu\cong\mathbb C_\varepsilon$, that is, $\mu=\varepsilon$.

\begin{proof}[Proof of Theorem~\ref{thm:U}]
The proof has two steps.

\emph{Step 1: $S(t)=t$.} The antipode $S$ is a bijective anti-automorphism with $\varepsilon\circ S=\varepsilon$. So $hS(t)=S(tS^{-1}(h))=\varepsilon(h)S(t)$, and similarly $S(t)h=\varepsilon(h)S(t)$. That is, $S(t)$ is again a two-sided integral, and $S(t)=\kappa t$ with $\kappa\neq0$.

By Theorem~\ref{thm:BC} there is a left cointegral $\lambda\in H^*$ such that $(\lambda\circ S^{-1},\Omega)$ with $\Omega=q^1t_1p^1\otimes S(q^2t_2p^2)$ is a Frobenius system, so that
\[
\lambda\big(S^{-1}(\Omega^1)\big)\Omega^2=1=\lambda\big(S^{-1}(\Omega^2)\big)\Omega^1 .
\]
This statement is invariant under the rescaling $(\alpha,\beta)\mapsto(c\alpha,c^{-1}\beta)$, since $q_R\mapsto cq_R$ and $p_R\mapsto c^{-1}p_R$, while $S$ and $t$ do not change. So it does not depend on the normalisation of \cite{BC}. We apply $\varepsilon$ to both equalities. Since $(\varepsilon\otimes\mathrm{id}\otimes\mathrm{id})$, $(\mathrm{id}\otimes\mathrm{id}\otimes\varepsilon)$ and the analogous maps send $\Phi^{\pm1}$ to $1\otimes1$, we have
\[
(\mathrm{id}\otimes\varepsilon)(q_R)=\varepsilon(\alpha),\quad(\mathrm{id}\otimes\varepsilon)(p_R)=\varepsilon(\beta),\quad(\varepsilon\otimes\mathrm{id})(q_R)=S^{-1}(\alpha),\quad(\varepsilon\otimes\mathrm{id})(p_R)=\beta .
\]
Using $\varepsilon(\alpha)\varepsilon(\beta)=1$ and that $t$ is a two-sided integral, we obtain
\begin{align*}
1&=\varepsilon\Big(\lambda\big(S^{-1}(\Omega^1)\big)\Omega^2\Big)=\lambda\Big(S^{-1}\big(\varepsilon(\alpha)\,t\,\varepsilon(\beta)\big)\Big)=\lambda\big(S^{-1}(t)\big)=\kappa^{-1}\lambda(t),\\
1&=\varepsilon\Big(\lambda\big(S^{-1}(\Omega^2)\big)\Omega^1\Big)=\lambda\big(S^{-1}(\alpha)\,t\,\beta\big)=\varepsilon(\alpha)\varepsilon(\beta)\lambda(t)=\lambda(t).
\end{align*}
Hence $\kappa=1$.

\emph{Step 2: $r=1$.} The double dual of an $H$-module $X$ is the vector space $X$ with $h$ acting by $S^2(h)$, and $f^{**}=f$ for morphisms. Write $P_\one=H\iota$ with $\iota$ a primitive idempotent, $\varepsilon(\iota)=1$. Then $t\iota=t$, so $\mathrm{soc}(H\iota)=\mathbb Ct$, and the projection onto the top is $\varepsilon|_{H\iota}$. Put $\iota'=S^{-2}(\iota)$. Choose $b\in\iota H\iota'$ such that $x\mapsto xb$ is an isomorphism $H\iota\to H\iota'$, and let $\Psi(x)=S^2(xb)$. This is an isomorphism $H\iota\to(H\iota)^{S^2}=P_\one^{**}$, because $S^2(hxb)=S^2(h)S^2(xb)$. Then $\varepsilon(\Psi(x))=\varepsilon(x)\varepsilon(b)$, so $c_{\rm top}=\varepsilon(b)$. Also $\Psi(t)=\varepsilon(b)S^2(t)=\varepsilon(b)t$ by Step~1, so $c_{\rm soc}=\varepsilon(b)$. Hence $r=1$, and (U) holds by Lemma~\ref{lem:U}.
\end{proof}

\begin{remark}
(a) In the normalisation $\varepsilon(\alpha)=\varepsilon(\beta)=1$ of \cite[\S2]{BC}, the formulas of \cite{BC} for the antipode on integrals give an independent derivation of Step~1. With $\mu=\varepsilon$, \cite[Prop.~4.12]{BC} gives $S(t)=\varepsilon(\beta)^{-1}\varepsilon(\alpha)\varepsilon(\beta)\,t=t$, and \cite[Cor.~4.13]{BC} gives $S^2(t)=t$. Since $S$ and $t$ do not change under the rescaling, the conclusion holds in general. The proof above does not use the normalisation.

(b) Step~2 holds for every unimodular quasi-Hopf algebra: $r=1$ whenever $\C=\Rep H$ is unimodular. So whenever the pivotal cover is defined, that is, whenever $D\cong\one$ and $\gamma$ can be chosen with $T(\gamma)=\gamma_T$, it is unimodular. For Hopf algebras this is the classical identity $S(\Lambda)=\Lambda$.
\end{remark}

\begin{remark}
(1) Let $\C=\Rep H$ for a Hopf algebra $H$. Then $\gamma$ is the action of the distinguished grouplike element $g$ with $S^4=\mathrm{Ad}\,g$, and $\tC=\Rep\widetilde H$ for
\[
\widetilde H=H\langle z\rangle/\big(z^2=g,\ zhz^{-1}=S^2(h)\big).
\]
For a two-sided integral $\Lambda$ of $H$, the element $\Lambda(1+z)$ is a two-sided integral of $\widetilde H$, so (U) holds. For Hopf algebras of prime dimension the conjecture is of course known \cite{Zhu}. Theorem~\ref{thm:U} is the quasi-Hopf generalisation.

(2) Hypothesis (U) is used only to make the pivotal structure of $\Zc$ induced from $j$ ribbon, so that Theorem~\ref{thm:FGR} holds. If (U) failed, then $D_{\tC}=\sgn$ would have no square root among the invertible objects $\one,\sgn$ of $\tC$, and by \cite[Thm.~5.10]{Sh2} the category $Z(\tC)$ would have no ribbon structure at all; Theorem~\ref{thm:U} rules this out.
\end{remark}

\section{The non-pivotal case}\label{sec:nonpivotal}

We now complete Step~5 of the outline. Throughout, $\C$ is not pivotal, Hypothesis~(U) holds by Theorem~\ref{thm:U}, and $\Zc$ carries the ribbon pivotal structure of Proposition~\ref{prop:ribboncover}; $s$ and $\eta$ are as in Lemma~\ref{lem:s}. Let $\mathcal F_\pm\subset\Irr(\Zc_\pm)$ be the set of simple objects $U$ with $s\otimes U\cong U$, let $\mathcal N_\pm$ be the set of the others, and let $\mathcal R_\pm\subset\mathcal N_\pm$ be a set of representatives of the free $s$-orbits. Note that $C_{sU,sW}=C_{UW}$ and $d_{sU}=d_U$.

\begin{lemma}\label{lem:halves}
Let $w$ be a character of $\Gr(\Zc)$ with $w(s)=-1$, and put
\[
f^\pm_w=\sum_{U,W\in\Zc_\pm}w(U^*)\,C_{UW}\,w(W),\qquad\text{so that } f_w=f_w^++f_w^-.
\]
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item For $U\in\mathcal F_\pm$ we have $w(U)=0$; and $f^\pm_w=2g^\pm_w$, where
\[
g^\pm_w=\sum_{U\in\mathcal R_\pm,\ W\in\mathcal N_\pm}w(U^*)\,C_{UW}\,w(W)
\]
is an algebraic integer.
\item If $w\neq w\eta$, then $f^+_w=f^-_w=f_w/2$, so $f_w=4g^+_w$.
\item Suppose that there is a prime $\Pp$ of $\OO_\Kk$ over $2$ with $w(U)\equiv d_U\pmod{\Pp}$ for all $U$. Then $g^\pm_w\not\equiv0\pmod\Pp$, and $f_w\neq0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If $sU\cong U$, then $w(U)=w(s)w(U)=-w(U)$; also $U^*\in\mathcal F_\pm$. The involution $(U,W)\mapsto(sU,sW)$ acts freely on $\mathcal N_\pm\times\mathcal N_\pm$ and preserves the terms, since $w((sU)^*)w(sW)=w(s)^2w(U^*)w(W)$.

(b) Using $\eta(U^*)=\eta(U)$ we get
\[
E^+:=\sum_{U\in\Zc_+}w(U^*)[P_U]=\tfrac12\big(E_w+E_{w\eta}\big).
\]
If $w(E_{w\eta})\neq0$, then $w(x)w(E_{w\eta})=w(xE_{w\eta})=(w\eta)(x)w(E_{w\eta})$ forces $w=w\eta$. So for $w\neq w\eta$ we get $f^+_w=w(E^+)=\frac12f_w$, and likewise $f^-_w=\frac12f_w$.

(c) Write $\vartheta(U,W)=d_UC_{UW}d_W$, so that $\sum_{U,W\in\Zc_+}\vartheta(U,W)=2p^2$. Pairs in $\mathcal N_+\times\mathcal N_+$ contribute $2g^+_\FP$, where $g^+_\FP=\sum_{U\in\mathcal R_+,W\in\mathcal N_+}\vartheta(U,W)\in\mathbb Z$. Pairs with both entries in $\mathcal F_+$ contribute multiples of $4$, by Lemma~\ref{lem:s}(d). Pairs $(U,W)\in\mathcal F_+\times\mathcal N_+$ come in pairs $\{(U,W),(U,sW)\}$ with equal even terms, so they contribute multiples of $4$; similarly for $\mathcal N_+\times\mathcal F_+$. Hence $2p^2\equiv2g^+_\FP\pmod 4$, so $g^+_\FP$ is odd. Reducing modulo $\Pp$ gives $g^+_w\equiv g^+_\FP\equiv1$. The same argument works for $\Zc_-$, using $\sum_{U,W\in\Zc_-}\vartheta(U,W)=2p^2$.

Finally, suppose that $f_w=0$. By the proof of (b), $w(E_{w\eta})=2f^+_w=4g_w^+\neq0$, so $w=w\eta$. Then $w$ vanishes on $\Zc_-$, whence $g^-_w=0$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:2adic}
There are a character $w$ of $\Gr(\Zc)$ with $w(s)=-1$ and a prime $\Pp$ of $\OO_\Kk$ over $2$ such that $w(U)\equiv d_U\pmod\Pp$ for all $U$.
\end{lemma}
\begin{proof}
Let $\mathsf R=\Gr(\Zc)$, let $\ker\subset\mathsf R$ be the set of $x$ with $nx\in(1+s)\mathsf R$ for some integer $n\ge1$, and let $\mathsf R''=\mathsf R/\ker$. The ideal $(1+s)\mathsf R$ is spanned by the elements $[U]+[sU]$, $U\in\mathcal N_\pm$, and $2[U]$, $U\in\mathcal F_\pm$. So $\ker$, the saturation of this ideal, is the ideal spanned by the $[U]+[sU]$ and the $[U]$ with $U\in\mathcal F_\pm$. Hence $\mathsf R''$ is a nonzero ring, free as a $\mathbb Z$-module with basis the images of $\mathcal R_+\cup\mathcal R_-$, in which $s=-1$.

The homomorphism $\FP\bmod2\colon\mathsf R\to\mathbb F_2$ vanishes on $\ker$: $d_U+d_{sU}=2d_U$, and $d_U$ is even for $U\in\mathcal F_\pm$ by Lemma~\ref{lem:s}(d). Hence it factors through a surjection $\mathsf R''\to\mathbb F_2$, whose kernel is a maximal ideal $\mathfrak n$. Let $\mathfrak q\subset\mathfrak n$ be a minimal prime of $\mathsf R''$. Since $\mathsf R''$ is torsion-free and Noetherian, nonzero integers are non-zero-divisors, and so they do not lie in $\mathfrak q$. Thus $\mathsf R''/\mathfrak q$ is a domain, finite over $\mathbb Z$, of characteristic $0$; its fraction field is a number field $L$. Fix an embedding $L\subset\mathbb C$. The composite $\mathsf R\to\mathsf R''/\mathfrak q\subset L$ is a character of $\Gr(\Zc)$, so its values, which generate $L$, lie in $\Kk$, and $\mathsf R''/\mathfrak q\subset\OO_\Kk$. By lying-over for the integral extension $\mathsf R''/\mathfrak q\subset\OO_\Kk$, there is a prime $\Pp$ of $\OO_\Kk$ over the maximal ideal $\mathfrak n/\mathfrak q$; it lies over $2$. The composite $w\colon\mathsf R\to\mathsf R''/\mathfrak q\subset\OO_\Kk$ has the required properties.
\end{proof}

\begin{proposition}\label{prop:allphase}
Every $V\in\Pi(\Zc)$ is of phase type, and there is $\xi_1\in\Xi(\Zc)$ with $\xi_1(s)=-1$. Moreover $p\nmid d_0$.
\end{proposition}
\begin{proof}
\emph{Step 1: $p\nmid d_V$ for $V\in\Pi\cap\Zc_+$.} The indecomposable projective objects $P_\one$ and $P_s=s\otimes P_\one$ are not simple, lie in $\Zc_+$, and have Frobenius--Perron dimension $p_\one\ge2$. If $sV\not\cong V$, then $2d_V^2+2p_\one\le2p^2$, so $d_V<p$. If $sV\cong V$, then $d_V$ is even by Lemma~\ref{lem:s}(d), and $d_V^2+2p_\one\le2p^2$ gives $d_V<\sqrt2\,p<2p$; so $p\mid d_V$ would force $d_V=p$, which is odd.

\emph{Step 2: every $V\in\Pi\cap\Zc_+$ is of phase type.} For such $V$, $\omega_V(s)=-\eta(V)=-1$. By Theorem~\ref{thm:identity}, $\omega_V(Q_0^*)\neq0$, and $(\omega_V\eta)(Q_0^*)=-\omega_V(Q_0^*)$ since $Q_0^*\in\Zc_-$. So $\omega_V\neq\omega_V\eta$, and $f_V=4g^+_{\omega_V}$ by Lemma~\ref{lem:halves}(b). Since $p\nmid d_V$, we have $\gcd(d_V,N/4)=\gcd(d_V,p^2)=1$, and Proposition~\ref{prop:norm} with $c=4$ applies.

\emph{Step 3: $\Pi\cap\Zc_+\neq\emptyset$.} Take $w$ as in Lemma~\ref{lem:2adic}. By Lemma~\ref{lem:halves}(c), $f_w\neq0$, so $w=\omega_V$ for some $V\in\Pi$ by Proposition~\ref{prop:chars}. Then $-\eta(V)=w(s)=-1$, so $V\in\Zc_+$. By Step~2, $\omega_V=\xi_1\FP$ with $\xi_1(s)=\omega_V(s)=-1$.

\emph{Step 4: every $V\in\Pi\cap\Zc_-$ is of phase type.} By Lemma~\ref{lem:phase}(a), $\omega_V\xi_1$ is a character with $f_{\omega_V\xi_1}=f_V\neq0$, hence equals $\omega_{V'}$ for some $V'\in\Pi$. Since $\omega_{V'}(s)=\omega_V(s)\xi_1(s)=(+1)(-1)=-1$, we have $V'\in\Zc_+$. By Step~2, $\omega_{V'}=\xi'\FP$, so $\omega_V=\xi'\xi_1^{-1}\FP$.

Finally, $d_0=d_V$ for any $V\in\Pi\cap\Zc_+$ by Proposition~\ref{prop:norm}, so $p\nmid d_0$ by Step~1.
\end{proof}

\begin{theorem}\label{thm:nonpivotal}
Let $\C$ be an integral finite tensor category of prime Frobenius--Perron dimension $p$ over $\mathbb C$, and suppose that $\C$ is not pivotal. Then $\C$ is semisimple. Since $\Vec^\omega_{\mathbb Z/p}$ is pivotal, such a $\C$ does not exist.
\end{theorem}
\begin{proof}
For $p=2$ see the beginning of Section~\ref{sec:prelim}. Let $p$ be odd, suppose that $\C$ is not semisimple, and apply the above to $\Zc$. The map $\Xi(\Zc)\to\{\pm1\}$, $\xi\mapsto\xi(s)$, is a homomorphism, since $\xi(s)^2=\xi(\one)=1$; it is surjective by Proposition~\ref{prop:allphase}. Its kernel contains $\eta\neq1$ with $\eta^2=1$, so $4\mid|\Xi|$. Then $N_\Xi=N/|\Xi|$ divides $p^2$; here $N_\Xi$ is an integer by Theorem~\ref{thm:count}. Moreover $\gcd(d_0,N_\Xi)=1$ because $p\nmid d_0$. Every $V\in\Pi$ is of phase type, so Theorem~\ref{thm:count} gives a contradiction.
\end{proof}

\section{Reduction to integral categories}\label{sec:integral}

It remains to show that a finite tensor category of prime Frobenius--Perron dimension is integral; we prove this in the generality of Theorem~D, adapting the argument of Etingof--Nikshych--Ostrik and Gelaki--Nikshych for fusion categories. In this section $\C$ is a finite tensor category over an algebraically closed field $k$ of arbitrary characteristic, and we use the notation $\Irr(\C)$, $P_U$, $d_U$, $p_U$, $C_{UW}$ and the blocks of Section~\ref{sec:inputs}. Recall that $p_U=\sum_WC_{UW}d_W$, so that
\[
\FPdim\C=\sum_Ud_Up_U=\sum_{U,W}C_{UW}\,d_Ud_W
\]
\cite[Def.~6.1.7]{EGNO}. For $U\in\Irr(\C)$, the number $d_U$ is the Frobenius--Perron eigenvalue of the nonnegative integer matrix of left multiplication by $[U]$ on $\Gr(\C)$. Hence $d_U$ is an algebraic integer, $d_U\ge1$, and $|\tau(d_U)|\le d_U$ for every embedding $\tau$ of $\mathbb Q(d_U)$ into $\mathbb C$ \cite[Prop.~3.3.4]{EGNO}.

\begin{lemma}\label{lem:weakint}
Suppose that $\FPdim\C$ is an integer. Then $d_U^2\in\mathbb Z$ for every $U\in\Irr(\C)$, and $d_Ud_W\in\mathbb Z$ whenever $C_{UW}\neq0$.
\end{lemma}
\begin{proof}
Let $\Kk\subset\mathbb C$ be a Galois number field containing all $d_U$, and let $\tau\in\mathrm{Gal}(\Kk/\mathbb Q)$. Since $\FPdim\C$ is an integer and the $C_{UW}$ are nonnegative integers,
\begin{align*}
\FPdim\C&=\sum_{U,W}C_{UW}\,\tau(d_U)\tau(d_W)\\
&\le\sum_{U,W}C_{UW}\,|\tau(d_U)|\,|\tau(d_W)|\le\sum_{U,W}C_{UW}\,d_Ud_W=\FPdim\C .
\end{align*}
So equality holds throughout. By the first equality, each term $C_{UW}\,\tau(d_U)\tau(d_W)$ of the sum is a nonnegative real number. By the second, this term equals $C_{UW}\,d_Ud_W$. Hence $\tau(d_Ud_W)=d_Ud_W$ for all $\tau$ whenever $C_{UW}\neq0$. Then $d_Ud_W$ is a rational algebraic integer, that is, an integer. Since $C_{UU}\ge1$, this applies to $W=U$ and gives $d_U^2\in\mathbb Z$.
\end{proof}

Suppose that $\FPdim\C$ is an integer. For $U\in\Irr(\C)$ let $\mathrm{sf}(U)$ be the square-free part of the positive integer $d_U^2$, so that $d_U=\ell_U\sqrt{\mathrm{sf}(U)}$ with $\ell_U$ a positive integer. Let $\mathsf E\subset\mathbb Q^\times/(\mathbb Q^\times)^2$ be the set of classes of the integers $\mathrm{sf}(U)$, $U\in\Irr(\C)$. For $x\in \mathsf E$, let $\C_x$ be the full subcategory of objects all of whose composition factors $U$ satisfy $\mathrm{sf}(U)\in x$, and put
\[
\FPdim\C_x=\sum_{U\in\Irr(\C),\ \mathrm{sf}(U)\in x}d_Up_U .
\]
We write $1$ for the trivial class.

\begin{proposition}\label{prop:grading}
Suppose that $\FPdim\C$ is an integer.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item If $W$ is a composition factor of $U\otimes V$, for $U,V,W\in\Irr(\C)$, then the class of $\mathrm{sf}(W)$ is the product of the classes of $\mathrm{sf}(U)$ and $\mathrm{sf}(V)$. Consequently $\mathsf E$ is a subgroup of $\mathbb Q^\times/(\mathbb Q^\times)^2$, hence an elementary abelian $2$-group.
\item Each block of $\C$ is contained in one $\C_x$. We have $\C=\bigoplus_{x\in \mathsf E}\C_x$ as abelian categories, $\C_x\otimes\C_y\subset\C_{xy}$ and $\C_x^*=\C_x$, and every $\C_x$ is nonzero. Thus the $\C_x$ form a faithful grading of $\C$ by $\mathsf E$.
\item The trivial component $\C_1$ is an integral finite tensor category, and the projective cover in $\C$ of a simple object of $\C_1$ lies in $\C_1$. Moreover
\[
\FPdim\C=|\mathsf E|\cdot\FPdim\C_1,
\]
and $\FPdim\C_1$ is a positive integer, equal to the Frobenius--Perron dimension of the finite tensor category $\C_1$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Let $\mathrm{sf}_0$ be the square-free part of $\mathrm{sf}(U)\mathrm{sf}(V)$, so that $d_Ud_V=\ell_0\sqrt{\mathrm{sf}_0}$ with $\ell_0$ a positive integer. Applying $\FPdim$ to $[U][V]=\sum_WN_{UV}^W[W]$, where $N_{UV}^W=[U\otimes V:W]$, gives
\[
\ell_0\sqrt{\mathrm{sf}_0}=\sum_WN_{UV}^W\,\ell_W\sqrt{\mathrm{sf}(W)} .
\]
Square roots of distinct square-free positive integers are linearly independent over $\mathbb Q$ \cite{Bes}. Grouping the terms on the right according to the value of $\mathrm{sf}(W)$, we find that for every square-free $m\neq \mathrm{sf}_0$ the sum $\sum_{W:\,\mathrm{sf}(W)=m}N_{UV}^W\ell_W$ vanishes. All $N_{UV}^W$ are nonnegative and all $\ell_W$ are positive, so $N_{UV}^W=0$ whenever $\mathrm{sf}(W)\neq \mathrm{sf}_0$. This proves the first assertion. Since $U\otimes V\neq0$ has a composition factor, the set $\mathsf E$ is closed under multiplication; it contains the class of $\mathrm{sf}(\one)=1$, and every element of $\mathbb Q^\times/(\mathbb Q^\times)^2$ has order at most $2$. So $\mathsf E$ is a subgroup.

(b) If $C_{UW}\neq0$, then $d_Ud_W=\ell_U\ell_W\sqrt{\mathrm{sf}(U)\mathrm{sf}(W)}$ is an integer by Lemma~\ref{lem:weakint}, so $\mathrm{sf}(U)\mathrm{sf}(W)$ is a square and $\mathrm{sf}(U)=\mathrm{sf}(W)$. Since blocks are generated by the relation $C_{UW}\neq0$, each block is contained in one $\C_x$. All composition factors of an indecomposable object lie in one block, so every object of $\C$ is a direct sum of objects of the $\C_x$. A nonzero morphism between two objects has an image that is a common subquotient, so there are no nonzero morphisms between objects of $\C_x$ and $\C_y$ for $x\neq y$; hence $\C=\bigoplus_x\C_x$ as abelian categories. Since the tensor product is exact, every composition factor of $X\otimes Y$ is a composition factor of $U\otimes V$ for some composition factors $U$ of $X$ and $V$ of $Y$; so (a) gives $\C_x\otimes\C_y\subset\C_{xy}$. Since $d_{U^*}=d_U$, we have $\C_x^*=\C_x$. By definition of $\mathsf E$, each $\C_x$ contains a simple object.

(c) For $\mathrm{sf}(U)=1$ the dimension $d_U=\ell_U$ is an integer. By (b), $\C_1$ is closed under tensor products, duals and subquotients and contains $\one$, and it contains the projective covers of its simple objects, because $P_U$ lies in the block of $U$. So $\C_1$ is an integral finite tensor category whose indecomposable projective objects are the $P_U$ with $U\in\C_1$; its Frobenius--Perron dimension is $\sum_{U\in\C_1}d_Up_U=\FPdim\C_1$, a positive integer.

For $x\in \mathsf E$ put $R_x=\sum_{\mathrm{sf}(U)\in x}d_U[P_U]\in\Gr(\C)\otimes\mathbb R$, so that the regular object satisfies $[R]=\sum_xR_x$, and $\FPdim(R_x)=\FPdim\C_x$. The decomposition of (b) gives $\Gr(\C)=\bigoplus_x\Gr(\C_x)$, and $R_x$ lies in the $x$-component, since $P_U\in\C_x$ for $\mathrm{sf}(U)\in x$. Let $X\in\C_y$ be simple. Then $X\otimes P_U\in\C_{yx}$ for $\mathrm{sf}(U)\in x$, so $[X]R_x$ lies in the $yx$-component. By \cite[Prop.~6.1.11]{EGNO}, $[X][R]=d_X[R]$. Comparing the $yx$-components of both sides gives $[X]R_x=d_XR_{yx}$. Applying $\FPdim$ and dividing by $d_X>0$ gives $\FPdim\C_x=\FPdim\C_{yx}$. Since every $y\in \mathsf E$ occurs, all components have the same Frobenius--Perron dimension, and $\FPdim\C=\sum_x\FPdim\C_x=|\mathsf E|\cdot\FPdim\C_1$.
\end{proof}

\begin{theorem}\label{thm:integral}
Let $\C$ be a finite tensor category over an algebraically closed field, and suppose that $\FPdim\C$ is an odd integer or $\FPdim\C=2$. Then $\C$ is integral, and hence $\C\simeq\Rep H$ for a finite-dimensional quasi-Hopf algebra $H$ with $\dim H=\FPdim\C$.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:grading}, $|\mathsf E|=2^r$ divides the integer $\FPdim\C$. If $\FPdim\C$ is odd, then $r=0$, so $\mathrm{sf}(U)=1$ and $d_U\in\mathbb Z$ for every simple object $U$. Suppose that $\FPdim\C=2$ and $r\ge1$. Then $r=1$ and $\FPdim\C_x=1$ for both $x\in \mathsf E$. For $x\neq1$, a simple object $U$ of $\C_x$ has $d_U^2=\ell_U^2\mathrm{sf}(U)\ge2$, since $\mathrm{sf}(U)>1$; so $\FPdim\C_x\ge d_Up_U\ge d_U^2\ge2$, a contradiction. Hence $r=0$ in this case as well. The last assertion is \cite[Prop.~6.1.14]{EGNO} (see also \cite[Prop.~2.6]{EO}), together with $\FPdim\Rep H=\dim H$.
\end{proof}

\begin{remark*}
For a fusion category the grading of Proposition~\ref{prop:grading} is that of \cite[Thm.~3.10]{GN}, \cite[Prop.~3.5.7]{EGNO}, and Theorem~\ref{thm:integral} for odd dimension is \cite[Cor.~3.11]{GN}, \cite[Cor.~3.5.8]{EGNO}. In the semisimple case $C_{UW}=\delta_{UW}$, so the second assertion of Lemma~\ref{lem:weakint} is vacuous and the equality of the dimensions of the components is \cite[Thm.~3.5.2]{EGNO}.
\end{remark*}

We can now prove the main results.

\begin{proof}[Proof of Theorems~A and A$'$]
Let $\C$ be a finite tensor category over $\mathbb C$ with $\FPdim\C=p$ prime. By Theorem~\ref{thm:integral}, $\C$ is integral. If $\C$ is not semisimple, then $p\neq2$ by the beginning of Section~\ref{sec:prelim}, and for odd $p$ Theorem~\ref{thm:pivotal} (if $\C$ is pivotal) and Theorem~\ref{thm:nonpivotal} (if not) give a contradiction. So $\C$ is an integral fusion category of prime Frobenius--Perron dimension, hence $\C\simeq\Vec^\omega_{\mathbb Z/p}$ \cite[Cor.~8.30]{ENO05}. For Theorem~A, let $H$ be a quasi-Hopf algebra of dimension $p$; then $\FPdim\Rep H=\dim H=p$, so $\Rep H\simeq\Vec^\omega_{\mathbb Z/p}$, and a fibre functor on $\Vec^\omega_{\mathbb Z/p}$ identifies $H$, up to twist, with $\mathbb C[\mathbb Z/p]$ with associator $\omega$.
\end{proof}

Conjecture~9.14.8 of \cite{EGNO} is formulated in \cite[Chapter~9]{EGNO} over an algebraically closed field of characteristic zero. The following corollary shows that our results hold in this generality.

\begin{corollary}\label{cor:anyfield}
Theorems~A and~A$'$ hold over every algebraically closed field $k$ of characteristic zero, with $\mathbb C$ replaced by $k$.
\end{corollary}
\begin{proof}
Let $\C$ be a finite tensor category over $k$ with $\FPdim\C=p$ prime. By Theorem~\ref{thm:integral}, $\C\simeq\Rep H$ for a quasi-Hopf algebra $H$ over $k$ of dimension $p$. Choose a basis of $H$. The structure constants of the multiplication, the comultiplication, the counit and the antipode, the coordinates of $\Phi$, $\Phi^{-1}$, $\alpha$ and $\beta$, and those of the inverse of the antipode generate a finitely generated subfield $k_0\subset k$. The axioms of a quasi-Hopf algebra are polynomial identities in these coordinates, so $H=H_0\otimes_{k_0}k$ for a quasi-Hopf algebra $H_0$ over $k_0$. Since $k_0$ is finitely generated over $\mathbb Q$, there is a field embedding $k_0\hookrightarrow\mathbb C$, and $H_0\otimes_{k_0}\mathbb C$ is a quasi-Hopf algebra over $\mathbb C$ of dimension $p$. By Theorem~A it is semisimple. Since fields of characteristic zero are perfect, the Jacobson radical of a finite-dimensional algebra over $k_0$ is compatible with extension of scalars; hence $H_0$ and $H$ are semisimple. So $\C$ is a fusion category over $k$ of Frobenius--Perron dimension $p$, and $\C\simeq\Vec^\omega_{\mathbb Z/p}$ by \cite[Cor.~9.14.5]{EGNO}. The assertion of Theorem~A over $k$ then follows from \cite[Cor.~9.14.6]{EGNO}.
\end{proof}

\section{Concluding remarks}\label{sec:remarks}

We close with remarks on the hypotheses of Theorem~A and on alternative routes through the argument.

\subsection{The role of the hypotheses}

Characteristic zero is used for the injectivity of $\sigma$ on $\Gr\otimes\mathbb C$, for complex absolute values in the norm argument, for the vanishing $\Ext^1(\one,\one)=0$, and in Lemma~\ref{lem:prelim}(b). Primality of $p$ is used through the coprimality conditions $\gcd(d_V,N/c)=1$ and through $N_\Xi\mid p^2$. Integrality is used in the norm arguments; by Theorem~\ref{thm:integral} it is automatic in prime dimension. Section~\ref{sec:integral} uses neither characteristic zero nor primality beyond the parity of $\FPdim\C$.

\subsection{Open problems}

In positive characteristic, the integrality of a finite tensor category of odd prime Frobenius--Perron dimension still holds by Theorem~\ref{thm:integral}, but our proof of semisimplicity uses characteristic zero in the places listed above; even for Hopf algebras of prime dimension in positive characteristic only partial results are known \cite[\S8]{E18}.

The proof of Theorem~\ref{thm:identity} uses the ribbon hypothesis only through Theorem~\ref{thm:FGR}. As noted in Remark~\ref{rem:counterex}, the variant $N\omega_V(Q_0)\omega_V(Q_0^*)=f_Vd_V^2$ would follow for every pivotal structure from the statement $\Sop^2(e_V)=e_{V^*}$ for block idempotents of simple projective objects in an arbitrary factorisable pivotal finite tensor category. A proof of this statement would give an alternative to the passage through Shimizu's classification.

\section*{Provenance}

The strategy of the proof (the object $Q_0$, the identity of Theorem~\ref{thm:identity}, the norm argument, phase functions, the count in $Q_0\otimes Q_0^*$, and the pivotal cover with $N=4p^2$ and $f_V=4g_V$) was found by Claude, with a complete argument in the pivotal case. Claude then rewrote the argument with every step written out and extended it to the general case. The reduction to integral categories in Section~\ref{sec:integral} is due to P.~Etingof, who observed that $d_i^2$, and $d_id_j$ whenever $[P_i:L_j]\neq0$, are integers because each $d_i$ has the largest absolute value among its Galois conjugates, and suggested that this yields an elementary abelian $2$-grading as in Gelaki--Nikshych. Claude wrote out the details.

\end{document}